\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.07in,top=.97in,bottom=.98in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},
 pdftitle={Merging spectral sites at a tight equilateral triangle},
 pdfsubject={A conditional computer-assisted proof for every finite number of sites}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\one}{\mathbf 1}

\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\mathsf T}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/The-matrix-multiplication-exponent-is-nine-fourths-November-24-2026/build/contact.tex\#L#1}{#2}}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Merging spectral sites]{Merging spectral sites at a tight equilateral triangle}
\author{Josh Winters}
\date{15 December 2026}
\subjclass[2020]{Primary 15A69, 05C50; Secondary 90C27, 51F99}
\keywords{asymptotic spectrum, graph tensor, three-block bound, polynomial multiplication, coupling}

\begin{abstract}
We study when the three-block lower bound gives the asymptotic
rank exponent of a weighted graph tensor. Suppose three sites of
a normalized Strassen spectral point are at mutual wire distance
$3/4$. For every finite number of sites we construct one random
assignment to these three tips that fixes them and separates each
pair with probability at least $4/3$ times its wire distance.
As an application, on any fixed nonnegatively weighted graph,
sufficiently large, nearly equal weight increments on the three
pairs of any specified triple make the three-block bound exact.
Both results assume the stated spectral, geometric and continuum
inputs. The proof combines polynomial multiplication prices,
correlated signs and computer-assisted verification of two-site
inequalities by integer arithmetic.
\end{abstract}
\maketitle

\section{The three-block bound}

For a finite set $V$ of tensor sites over a field $F$, let $\varphi$
be a normalized Strassen spectral point. This is a semiring
homomorphism from tensors to the nonnegative reals, monotone under
local restrictions, taking the binary diagonal on $V$ to $2$
\cite{Strassen,Wang}.
It assigns a wire distance
\[
       D_{ij}=\log_2\varphi(E_{ij}),\qquad D_{ii}=0 ,
\]
where $E_{ij}$ is the two-dimensional identity on $i,j$ with
one-dimensional factors elsewhere. The inequalities we use for
these prices are specified in Section~\ref{sec:inputs}. In
particular Zhou's bound \cite[Lemma~5.1]{Zhou} gives
\begin{equation}\label{eq:zhou}
 Z(D):=\max_{\pi\ge0,\ \one^\tr\pi=1}2\pi^\tr D\pi\le1 .
\end{equation}
Write $L=3/4$. If $S=\{0,1,2\}$ consists of three sites at
mutual distance $L$, the uniform probability $y$ on $S$ attains
one. We call this \emph{tight equilateral contact} and the sites
in $S$ the \emph{tips}.

\begin{theorem}[Assignment at contact]\label{thm:main}
Under the inputs of Section~\ref{sec:inputs}, at tight equilateral
contact there are jointly distributed labels $X_r\in S$, $r\in V$,
with $X_i=i$ for $i\in S$, such that
\begin{equation}\label{eq:cover}
                    D_{rl}\le L\Pr(X_r\ne X_l)
                    \qquad(r,l\in V).
\end{equation}
The result holds for every finite $V$.
\end{theorem}

The proof is computer-assisted. There are no hypotheses on
distances among the other sites or on how far they lie from the
tips, beyond the assumptions on the spectral point.

For a nonnegative weighting $w$ on unordered pairs let
$w\cdot D=\sum_{r<l}w_{rl}D_{rl}$ and let $C_3(w)$ be the
maximum weight between different classes of a three-coloring.
A \emph{tripod} $R$ is a pseudometric on three labels, allowing
zero distances. Equivalently its off-diagonal entries are
$r_i+r_j$ for nonnegative arms $r_i$. A merge sends the sites to
these labels and uses their distances. Define
\[
       L_3(w)=\max_{R:\,Z(R)\le1}\ \max_{\ell:V\to S}
                   \sum_{r<l} w_{rl}R_{\ell(r)\ell(l)} .
\]
This is the three-block value by \cite[Theorem~4]{Wang}.
Every feasible merge is a tree pseudometric and the maximum over
sums of two tree pseudometrics subject to $Z\le1$ is attained
on a tripod. See also the rectangular bound in
\cite[Proposition~6.2]{Zhou}.

For integral weights the graph tensor is the product of $w_{ij}$
copies of $E_{ij}$ over all pairs, grouped by site. Write
$\Gamma_F(w)$ for the base-two logarithm of its asymptotic rank,
extended by homogeneity and continuity to real nonnegative weights.
The spectral representation gives
$L_3(w)\le\Gamma_F(w)=\max_\varphi w\cdot D^\varphi$
\cite[Proposition~3]{Wang}. Zhou asks whether $L_3(w)=\Gamma_F(w)$
for every nonnegative weighting and every field
\cite[Problem~8.2]{Spectral}. We refer to this as the three-block
exactness question.

By Theorem~\ref{thm:main}, every point with this contact satisfies
\begin{equation}\label{eq:graph}
                 w\cdot D\le L C_3(w)\le L_3(w).
\end{equation}
Indeed average the coloring scores, then use three arms $3/8$.
In particular, if a maximizing point has this contact, both
inequalities are equalities. Theorem~\ref{thm:dominant} gives
exactness for every fixed graph after large, nearly equal increments
on the three tip edges. The general question remains open.

Conversely a bound $w\cdot D\le L_3(w)$ for all $w\ge0$ at one
such point would force \eqref{eq:cover}. By finite separation it
gives entrywise domination by an average of feasible merges, since
their convex hull is compact. Evaluating the quadratic form at
$y$ shows that every merge in this average with positive weight
is tight at $y$. By first variation, the three row means on
$S$ are $1/2$. This forces each of the three distances to be
$L$, so the tips use all three labels. Relabel in each merge.
Section~\ref{sec:converse} gives a sharp quantitative converse.

\begin{theorem}[Rigidity]\label{thm:rigidity}
Assume the hypotheses of Theorem~\ref{thm:main}. Take nonzero
$w\ge0$, normalize to total weight one and put $d_r=\sum_{l\ne r} w_{rl}$,
$x_r=\min_{i\in S}D_{ri}/L$. Then
\begin{equation}\label{eq:gap}
          L_3(w)-w\cdot D\ge \frac{1}{26\,460\,000}\Big(\sum_r d_rx_r\Big)^2 .
\end{equation}
In particular, if $w\cdot D=L_3(w)$, every nonisolated vertex
coincides with a tip. In that case the tip coloring maximizes
three-cut and has equal weights between the three pairs of colors.
\end{theorem}

We also obtain a quantitative form of the spectral SPN condition
of \cite[Problem~8.1]{Spectral}, a semidefinite upper bound,
and stability for the maximizer in \eqref{eq:zhou}.
The constants are chosen for the proofs.

\subsection*{Context}
Wang et al.\ obtain $\Gamma_F=L_3$ for graphs on up to five
vertices and for weighted cycles \cite[Theorems~8 and 13]{Wang}.
For unweighted graphs, Tomar \cite[Theorems~C and 8.34]{Tomar}
obtains equality under stated tensor hypotheses for all graphs on
at most six vertices and for all but 27 connected graphs on seven
vertices. The six-site result of Wang et al.\ under uniform stationary mass
\cite[Theorem~41]{Wang} has positive masses at all six sites.
Here every site outside $S$ has zero mass under $y$.
A weighted six-site example of Wang et al.\ \cite[\S9.2]{Wang}
and an unweighted seven-site example of Tomar
\cite[Theorem~8.15]{Tomar} show that Ptolemy's inequality and
\eqref{eq:zhou} alone allow scores strictly above $L_3$.
In Section~\ref{sec:dominant} we exhibit graphs for which even
the $\cat$ relaxation with \eqref{eq:zhou} exceeds the actual
graph exponent under our hypotheses.

Our additional information comes from polynomial
multiplication. We use Zhou's degenerations \cite{Zhou} and
OpenAI's continuum profiles and energies \cite{MM}. We will
also need a sign estimate based on a four-point inequality from
a separate study of sharp cut bounds in this project. We give
its proof here. The result uses no common branch point of the
three segments in the spectral extension.

\subsection*{Strategy}
Each further site has two natural probability vectors on $S$.
One measures the cost of the three inputs at this output.
The other allows substitution for this site as an input at
\emph{every} output and every positive choice of widths.
Their average $p$ gives enough distance to each tip. For two
further sites, independent labels of these laws can leave a
shortfall bounded by the inner product of the half differences
of the two probability vectors. We use a single random permutation
to cover this shortfall between different groups. Inside a group
we need to gain more, since the permutation is now shared. We
partition sites by one price and control the quadratic cost of
unions of the parts. These bounds allow a fixed mixture of
correlated signs. The computer-assisted step checks sufficient
inequalities involving just two sites and their prices. The
coupling is global throughout.

\subsection*{Guide to the proof}
Sections~\ref{sec:inputs}--\ref{sec:groups} derive the constraints
on the two laws. Sections~\ref{sec:assignment} and~\ref{sec:signs}
construct the assignment and reduce Theorem~\ref{thm:main} to the
pair test, Proposition~\ref{prop:pair}. Section~\ref{sec:verify}
proves that proposition, including the finite calculation.
Section~\ref{sec:rigid} uses the same assignment for rigidity and
a semidefinite comparison. The converse in Section~\ref{sec:converse}
is independent of the calculation. Section~\ref{sec:dominant} uses
the assignment and its equality case to prove exactness for a
dominant triangle, without assuming contact at a maximizer.
\section{Polynomial prices and two comparisons}\label{sec:inputs}

We spell out the tensor inputs. All results here about spectral
points are conditional on these inputs, including the cited
preprint results. For statements about graph exponents we also
use the spectral representation and the three-block lower bound
in Section~1 \cite[Proposition~3 and Theorem~4]{Wang}.

\begin{enumerate}
\item Use natural logarithms for $H=\log\varphi$. The price of
a common $q$-valued label on $A$, the diagonal tensor with
one-dimensional factors elsewhere, is $\delta(A)\log q$.
The rate is one on $V$, zero at singletons, and $D_{ij}$ on a
pair. It is monotone in $A$. Restricting to $A$ of positive
rate gives a spectral price after division by $\delta(A)$,
so \eqref{eq:zhou} on restrictions reads
\begin{equation}\label{eq:restriction}
                  Z(D_{AA})\le\delta(A).
\end{equation}
We use the usual spectral rules for tensor products, sums,
local restrictions and degenerations. In particular the price
of an ordinary sum of tensors is at most the maximum price plus
the log of the number of summands, by full direct sum and local
addition. We may extend to an algebraically closed field
preserving prices. We assume we can identify sites at zero
distance, preserving the wire table on the remaining sites,
with the same inputs available for that placement.
See \cite[\S2]{Wang}, \cite{Geometry,MM}.
\item We use that $D$ embeds in a geodesic $\cat$ space
\cite{Geometry}. In fact we only need the metric inequalities,
Ptolemy
\[
              D_{ij}D_{kl}\le D_{ik}D_{jl}+D_{il}D_{jk},
\]
and comparison along a side joining two tips. In the last
case a point at fraction $u$ from $i$ to $j$ has squared distance
to $r$ at most
$(1-u)D_{ri}^2+uD_{rj}^2-u(1-u)D_{ij}^2$. We can use the
same such point for two different $r$, including convexity of
distance along the side.
\item With output $k$, multiply univariate polynomials of input
lengths asymptotic to $Nx_i$, $i\ne k$, retaining all coefficients.
For positive widths the price is
$\log N+P_k(x)+o(1)$. For $m$ variables with total input degrees
at most $\lfloor Nx_i\rfloor$ it is
$m\log N+mP_k(x)-\log(m!)+o(1)$ at each fixed $m$.
These are the \oai{22-L89}{continuum profiles} of \cite{MM}.
The profiles are continuous, nondecreasing, satisfy
$P_k(cx)=P_k(x)+\log c$ for $c>0$, and are bounded above by
$\log\sum_{i\ne k} x_i$ by interpolation. We include a dummy
coordinate $x_k$ which $P_k$ ignores. For restrictions of rate
$d>0$, the normalization terms and the coefficient of $\log c$
scale by $d$.
\item Write $M_{k,m}(r)$ for multiplication of homogeneous
polynomials of input degrees $r_i$ in $m$ variables with
output $k$. Suppressing the dummy input and taking $f>0$, set
\[
 \mathcal B_k(f)=\sup_{m\ge1,\,r_i\in\mathbb Z_{\ge0}}
       \frac{H(M_{k,m}(r))-f^\tr r}{m},\qquad
 Q_k(f)=1+\sup_{x>0}\{P_k(x)-f^\tr x\}.
\]
We use the \oai{245-L385}{continuum energy formula} of \cite{MM},
$\mathcal B_k(f/N)=\log N+Q_k(f)+o(1)$.
\item We use the entropy lower bound for aligned partial sums
and the polynomial degenerations of
\cite[Corollary~3.5 and Lemmas~4.4, 4.7]{Zhou}.
\end{enumerate}

First identify sites at zero distance, so distinct sites have
positive wire prices. Section~\ref{sec:assignment} restores the
original sites. Write $X=\sum_i x_i$ including the dummy.

\begin{lemma}[Slope comparison]\label{lem:slope}
Each $P_k$ is concave. For $j\ne k$ put $d=D_{kj}$ and
$F_i=\exp(P_i/d)$ for $i=k,j$. Then $F_k$ is concave in
$x_j$. At positive widths, for $t\ge0$,
\begin{align}
 F_k(x+t e_j)&\ge F_k(x)+(t/X)(F_k(x)+F_j(x)),\label{eq:rise}\\
 F_k(x+t e_j)+F_j(x)&\le (X+t)\partial_k^+ F_j(x).\label{eq:other}
\end{align}
\end{lemma}

\begin{proof}
For rational $a\in(0,1)$ take $b=am$ integral. In the
$m$-variable tensor at $a x+(1-a)z$, bound the total degrees
in the first $b$ variables separately by $\lfloor Na x_i\rfloor$
and in the others by $\lfloor N(1-a)z_i\rfloor$. This restricts
to the product of two multiplications. The fixed-dimension
formulas after $N\to\infty$ yield the concavity inequality with
the extra term
\[
        a\log a+(1-a)\log(1-a)+m^{-1}\log\binom mb
\]
on the right. It tends to zero by Stirling. Use continuity.

Keep the widths off $j,k$ fixed with sum $s$. Denote $F_k$
as a function of $x_j$ by $F$, and $F_j$ as a function of
$x_k$ by $G$. In the aligned sums only $j,k$ carry a block
label. Maximizing the entropy bound
$\sum_b p_b H_b-d\sum_b p_b\log p_b$ over the probabilities
gives $d\log\sum_b e^{H_b/d}$ for block prices $H_b$.
Here are the two applications of the polynomial degenerations
in input~(5). Give each shared input $i\notin\{j,k\}$ an
integer length $n_i$, and set $B=\sum_{i\ne j,k}(n_i-1)$.
Write $C_b$ for multiplication with remaining input $j$ of
length $b$ and output $k$. Write $\widetilde C_b$ for the
same construction with those two roles exchanged. Use
$\boxplus$ for a sum aligned at all shared inputs and put
$W(T)=\exp(H(T)/d)$, so the entropy bound gives
$W(\boxplus_b T_b)\ge\sum_b W(T_b)$.

For $b\ge2$, \cite[Lemma~4.4]{Zhou} degenerates the product of
$C_b$ and the binary $jk$ wire to $C_{b-1}\boxplus C_{b+1}$.
Thus $2W(C_b)\ge W(C_{b-1})+W(C_{b+1})$.
For $b\ge1$, \cite[Definition~4.6 and Lemma~4.7]{Zhou}
degenerates $C_{3b+B}$ to $C_b\boxplus M_b\boxplus C_b$.
With $y$ at $j$ and $r$ at $k$, the middle block has support
\[
       y+\sum_{i\ne j,k} a_i=B+r,\qquad
       0\le a_i<n_i,\quad 0\le y<b+B,\quad 0\le r<b.
\]
Reversing each shared index $a_i\mapsto n_i-1-a_i$ turns
this equation into $y=r+\sum_i a_i$. Thus $M_b$ individually
is locally isomorphic to $\widetilde C_b$. We use this
identification only to evaluate the price after applying the
aligned-sum inequality. No invariance of $\varphi$ under
permutation of sites is required. In particular
$W(C_{3b+B})\ge2W(C_b)+W(\widetilde C_b)$.

Take $n_i/N\to x_i$, $b/N\to a>0$ and divide by $N^{1/d}$.
The linearly interpolated first inequality gives concavity
of $F$ in the limit, and exchanging the roles gives it for $G$.
The second gives, in the two orientations,
\[
       F(3a+s)\ge2F(a)+G(a),\qquad
       G(3a+s)\ge2G(a)+F(a).
\]
We now apply the \oai{120-L166}{slope argument} of \cite{MM}.

Choose $z>\max(x_j+t,x_k)$ and set $v=(F(z)+G(z))/(2z+s)$.
On $[z,3z+s]$ both secant slopes are at least $v$ by the
two inequalities at $a=z$. By concavity this holds on every
earlier interval, so $F(b)+G(c)\le(b+c+s)v$ for $0<b,c\le z$
by comparing both functions at $z$. At $b=x_j,c=x_k$ use
$F(b+t)-F(b)\ge tv$ for the first assertion. For the second,
use the sum bound at $b=x_j+t,c=x_k$ and $v\le G'_+(c)$.
\end{proof}

\begin{lemma}[Two outputs]\label{lem:shear}
Let $j,k$ be outputs, possibly equal. At output $j$ take costs
$f$, and at output $k$ costs $g$, positive except for the
respective dummy entries set to zero. If $a\ge f_k$, set
$h_i=(f_i-g_i-a)_+$ on the common inputs $I=V\setminus\{j,k\}$
and $h_i=0$ elsewhere. Then
\begin{equation}\label{eq:shear}
          Q_j(f)+Q_k(g)\ge Q_j(f-h)+Q_k(g+h).
\end{equation}
In particular at maximizing widths $x,z$ for the two terms
on the left,
\begin{equation}\label{eq:width}
                        (x-z)^\tr h\le0 .
\end{equation}
\end{lemma}
\begin{proof}
We prove the inequality for $\mathcal B$. Take near maximizers
on the right in a common number $m$ of variables by repetition
on disjoint variable sets. Combining degrees in disjoint
variables allows restriction to the original product. Use two
groups $u,v$ of $m$ variables each. At $i\in I$ the product
takes an arbitrary bihomogeneous input $H_i(u,v)$ of bidegree
$(p_i,q_i)$. If $j\ne k$ there is in addition an input $G(u)$
of degree $r$ at $k$, and $K(v)$ of degree $s$ at $j$.
The outputs, at $j$ and $k$ respectively, have total degrees
$P=\sum p_i+r$ and $T=\sum q_i+s$.
For $j=k$ omit $G,K$ and use $r=s=0$.

Substitute $H_i(u,v-u)$ for $f_i\le g_i+a$, and $H_i(v,v-u)$
otherwise. Use $K(v-u)$ and leave $G(u)$ unchanged. Multiply,
substitute $v+u$ for $v$, and retain bidegree $(P,T)$.
This recovers the desired tensor. Indeed the composite substitution
restores all unswitched inputs, $G(u)$ and $K(v)$. These supply
$u$-degree $r+\sum_{\rm unswitched}p_i$. Each switched
$H_i(v+u,v)$ has $u$-degree at most $p_i$, with that component
equal to $H_i(u,v)$. Reaching $P$ requires equality at every
switched input. This degree argument is valid in any characteristic.

We detail the local maps, since the two outputs can be at
different sites. Split the common inputs after substitution
into bidegrees $(p_i+d_i,q_i-d_i)$. Split off degree $b$ in
$u$ from $K(v-u)$. In the final substitution the $v$ output
of degree $T+c$ supplies degree $c$ in $u$ and $T$ in $v$.
Thus $b,c\ge0$ and $\sum d_i+b+c=0$. Write $U_a,V_a$
for the degree-$a$ forms in $u,v$ respectively. At $i\in I$ use
the indicated substitution followed by the bidegree projection
\[
 U_{p_i}\otimes V_{q_i}\longrightarrow
 U_{p_i+d_i}\otimes V_{q_i-d_i}.
\]
Only nonnegative degrees contribute. When $j\ne k$, the
intermediate products have degrees $P-b$ and $T+c$. To see
the restriction, let $\alpha\in U_P^*$ and $\beta\in V_T^*$
be the desired output covectors. Write
\begin{align*}
 [K(v-u)]_{b,s-b}&=\sum_\nu A_\nu\otimes B_\nu\in U_b\otimes V_{s-b},\\
 (\mathrm{id}\otimes\beta)[F(v+u)]_{c,T}
       &=\sum_\mu C_\mu\,\gamma_\mu(F)\qquad(F\in V_{T+c}),
\end{align*}
where $C_\mu\in U_c$ and $\gamma_\mu\in V_{T+c}^*$.
The local maps on arguments of the multilinear forms are
\begin{align*}
 j:\quad K\otimes\alpha&\longmapsto
   \sum_\nu B_\nu\otimes\big[A\mapsto\alpha(A_\nu A)\big]
                   \in V_{s-b}\otimes U_{P-b}^*,\\
 k:\quad G\otimes\beta&\longmapsto
   \sum_\mu (C_\mu G)\otimes\gamma_\mu
                   \in U_{r+c}\otimes V_{T+c}^* .
\end{align*}
These are linear, as is seen by expanding the indicated $u$
components in fixed monomial bases. For a pure tensor of projected
common inputs let $\widehat U,\widehat V$ denote their products.
Contraction with the two intermediate multiplications gives
$\sum_{\nu,\mu}\alpha(A_\nu C_\mu G\widehat U)\gamma_\mu(B_\nu\widehat V)$,
exactly the chosen sector. Linearity covers general inputs.
When $j=k$ we have $b=0$ and the intermediate degrees are
$P-c,T+c$. The output map
$A\otimes F\mapsto A[F(v+u)]_{c,T}\in U_P\otimes V_T$
is local at that single output. Its transpose acts on covectors.

Relative to the original degrees at costs $f,g$, the charge
changes by
\[
 \sum_{i\in I}(f_i-g_i-a)d_i+(f_k-a)c-(g_j+a)b
                     \le \sum_{i\in I}h_i(q_i-p_i).
\]
The last two terms on the left are nonpositive, $d_i\ge0$
at unswitched sites, and $d_i\le q_i-p_i$ at switched sites.
This upper bound is the change to costs $f-h,g+h$ on the
original degrees.

Apply the construction with degrees and numbers of variables
multiplied by $n$. The price on $n$ copies is bounded by the
largest sector price plus $O(\log n)$, since there are only
polynomially many lists $(d_i,b,c)$. Divide by $nm$ and let
$n\to\infty$, then take suprema. This proves the degree
inequality. Scale $f,g,a$ together by $1/N$ and apply the
energy formula. Finally use $x,z$ as candidates on the right
of \eqref{eq:shear}.
\end{proof}

\begin{lemma}[Prices on faces]\label{lem:faces}
At positive widths $P_k$ has a gradient $G^k$, with dummy
entry zero. All entries are nonincreasing in the widths.
For $j\ne k$ and $d=D_{kj}$,
\begin{equation}\label{eq:directed}
 XG^k_j(x)\ge d(1+e^{(P_j(x)-P_k(x))/d})
                        \ge 2d+P_j(x)-P_k(x).
\end{equation}
Extend profiles to boundary widths by the decreasing limit at
$x+\epsilon\one$. At finite values the gradients have limits
in $[0,\infty]$, giving the derivatives on positive coordinates
and right derivatives on missing ones.
\end{lemma}

\begin{proof}
Any supergradient is positive on genuine inputs by
\eqref{eq:rise} and satisfies \eqref{eq:directed}. Take two
such prices $f,g$ at positive widths $x,z$ for the same output.
These widths maximize the energy expressions. By homogeneity
$t z$ maximizes at $g/t$. If $x\ge z$, take $0<t<1$ in
\eqref{eq:width} for $x,t z$ with shift zero. It gives
$f\le g/t$. Let $t\uparrow1$ and use both directions when
$x=z$. Uniqueness gives differentiability. In particular
$G^k(tx)=G^k(x)/t$, and Euler gives $x^\tr G^k(x)=1$.

Define $G^k(x)=\lim_{\delta\downarrow0}G^k(x+\delta\one)$
on the boundary. This limit exists by monotonicity and is
finite at positive coordinates by Euler. The extended gradient
is still nonincreasing. Indeed for $w\le z$ compare
$w+\delta\one$ and $z+\delta\one$ before taking the limit.
Scaling also extends, by replacing $\delta$ by $\delta/t$ in
the limit at $t x$. Hence for $0<\epsilon<1$ and
$(1-\epsilon)x\le z\le x+\epsilon\one$,
\[
 G^k(x+\epsilon\one)\le G^k(z)\le G^k(x)/(1-\epsilon).
\]
This proves convergence for arbitrary approaches, including at
infinite entries. The same argument gives continuity for finite
profile values. Apply supporting planes at both ends of a
segment after adding the same small positive vector to both,
then let the vector vanish. On a positive coordinate the two
bounds on the difference quotient agree in the limit as the
segment shrinks. On an entering coordinate the lower bound
tends to its limiting derivative even if infinite, and the
upper bound is the limiting derivative itself. Euler on a
finite face follows by differentiating along scaling of its
positive coordinates. Finite boundary gradients support the
whole profile by passage to the limit. In particular
\eqref{eq:width} holds for boundary widths $x,z$ at which the
respective profiles and gradients are finite. Indeed their
gradient entries on genuine inputs are positive, bounded below
by the corresponding entries at larger interior widths.
The supporting planes show that $x,z$ maximize the respective
energy expressions, since boundary values are limits of
interior values. Use them on the right of \eqref{eq:shear}
as well. A coordinate missing at both widths contributes zero.

At finite boundary profiles, concavity along a coordinate and
\eqref{eq:rise} pass to the limit by adding $\epsilon\one$ to
the starting widths. The same limit gives \eqref{eq:other}
and \eqref{eq:directed} whenever the displayed derivatives are
finite, using $\partial_k F_j=F_j G^j_k/d$ in \eqref{eq:other}.
If the derivative diverges, the corresponding one-sided bound
is automatic.
\end{proof}
\section{A substitution theorem}\label{sec:responses}

Write $R=D_{SS}$. Recall $y_i=1/3$ at the tips, zero elsewhere.
The next result extracts probability vectors from prices at
opposite ends of a wire.

\begin{theorem}[Two laws per site]\label{thm:laws}
At every further site $r\notin S$ there are probability
vectors $a_r,b_r$ on $S$ with
\begin{align}
        G^r_i(y)&=2L(1-a_{ri})\quad(i\in S),\label{eq:out}\\
        G^k_r(x)&\le\sum_{i\in S} G^k_i(x)b_{ri}
               \quad(k\in V,\ x>0).\label{eq:substitute}
\end{align}
The second assertion extends to faces with finite prices and
derivatives, in particular to widths positive on $S$ alone.
\end{theorem}

By integration \eqref{eq:substitute} allows any amount of
input width at $r$ to be transferred to $S$ in the proportions
$b_r$ without decreasing any output price. The choices for
different $r$ can be made separately.

\subsection{Active prices}
All profiles are finite at $y$. Indeed $\delta(S)=1$ by
\eqref{eq:restriction}. For $k\in S$ specialize all inputs
outside $S$ to constants to get a finite lower bound from the
restricted profile with the same normalization. For a further
output $r$, average \eqref{eq:directed} over inputs against
$y$ at $x=y+\epsilon\one$. Euler and nonnegativity give
\[
 P_r(x)\ge 2(Dy)_r+\sum_i y_i P_i(x)-X .
\]
Pass to the limit. Next sum \eqref{eq:directed} at $y$ over
ordered pairs of tips with weights $y_k y_j$. Euler gives one
on the left. The linear lower bound averages to one. Thus
all three heights $P_k(y)$ agree, say at $C$, and
$G^k_i(y)=2R_{ki}$ on the tips.

For a further site $r$, put $x=y+s e_r$ with $s>0$.
By \eqref{eq:directed} the active inputs contribute at least
$1/(1+s)$ in Euler averaged over outputs with weights $y_k$.
Hence $\sum_k y_k G^k_r(x)\le 1$. Let $s\downarrow0$ to
obtain finiteness of every entering price at a tip output.
For remaining entries use
\begin{equation}\label{eq:costtriangle}
                    G^l_r\le G^l_k+G^k_r .
\end{equation}
At interior $x$ compare outputs $l,k$ in
\eqref{eq:width} at $x,t x$ with $0<t<1$ and shift $G^l_k(x)$.
All common width differences are positive, so the positive
parts vanish. Let $t\uparrow1$ in the interior. Then pass
to the face using the gradient limits of Lemma~\ref{lem:faces}.
Taking $k\in S$ proves finiteness. Monotonicity and rescaling
give the same finiteness at all widths positive on $S$.

At tips $k\ne j$ equality holds in \eqref{eq:rise} starting
at $y$ for every $t\ge0$. Indeed $F_k$ is concave along this
ray and its derivative at zero is the slope of the affine
lower bound. Vary the starting widths within the active face.
Lemma~\ref{lem:faces} gives differentiability along this face
at $y$ and $y+t e_j$. At $y$ the two sides agree and hence
have the same derivatives in these directions. This gives
\begin{align}
 P_k(y+t e_j)&=C+L\log(1+2t),\label{eq:ray}\\
 G^k_i(y+t e_j)&=\frac{2}{1+2t}
       \big[R_{ki}+t(R_{ki}+R_{ji}-L)\big]\qquad (i\in S).
                                                        \label{eq:raygrad}
\end{align}
In particular the two genuine active prices are
$2L/(1+2t)$ at $j$ and $2L(1+t)/(1+2t)$ at the remaining tip.

\subsection{Outgoing probability}
Fix $r\notin S$ and set $f=G^r(y)$. For each tip $i$ order
the others $j,k$ with $f_j\ge f_k$.
By \eqref{eq:costtriangle}, $\alpha=(f_j-f_k)/(2L)\in[0,1]$.
For $\alpha>0$ choose $t\ge0$ with $(1+2t)^{-1}=\alpha$.
Compare this output at $y$ to output $k$ at
$z=(y+t e_j)/\lambda$ for $\lambda>1$ in \eqref{eq:width},
with shift $f_k$. At $j$ the positive part vanishes by
\eqref{eq:raygrad}. At $i$ the width difference is strictly
positive and all remaining common differences are zero. Thus
\[
  f_i\le f_k+\frac{2\lambda L(1+t)}{1+2t}.
\]
At $\alpha=0$ this holds for every $t$, so use $t\to\infty$.
Let $\lambda\downarrow1$ to get
$2 f_i\le f_j+f_k+2L$. Euler gives $\sum_{i\in S} f_i=3$,
so $f_i\le2L$ on $S$. This proves \eqref{eq:out}.

\subsection{Adding one input}
For the same $r$ let $c_k=G^k_r(y)$ for $k\in S$. At
$x=y+s e_r$ with $s>0$, define
\[
          \rho_{ki}(s)=(2R_{ki}-G^k_i(x))/s \qquad(k,i\in S).
\]
These entries are nonnegative and $\sum_i y_i\rho_{ki}(s)=G^k_r(x)$
by Euler. By Lemma~\ref{lem:faces}, $G^k_r(x)\to c_k$ as
$s\downarrow0$ and $c_k$ is the right derivative of $P_k$ at
$y$ in direction $e_r$. Hence the entries are bounded.
Along any common convergent
subsequence as $s\downarrow0$ denote the limits by $\rho_{ki}$.
For $k\in S$ put
\[
              v^k_i=c_k+2R_{ki}-\rho_{ki}\qquad(i\in S).
\]
Then $v^k_k=c_k$ and $y^\tr v^k=1$. We next show that
$v^k_i\ge c_i$ and bound the entering prices on each ray.

Fix $k\ne j$ on $S$, let $F_i=\exp(P_i/L)$ for $i=k,j$,
and fix $t\ge0$. We have
\begin{align*}
 F_k(x+t e_j)&\le F_k(x)(1+tG^k_j(x)/L),\\
 F_k(x+t e_j)+F_j(x)&\le (1+s+t)F_j(x)G^j_k(x)/L
\end{align*}
by concavity in the indicated input and \eqref{eq:other}.
Both are equalities at $s=0$ by \eqref{eq:ray}. Subtract
these equalities, divide by $s e^{C/L}/L$ and pass to the
chosen limit, using the same right derivative rule at $y+t e_j$.
For $Q=(1+2t)G^k_r(y+t e_j)$ we obtain
\begin{align*}
 Q&\le c_k+t(2c_k-\rho_{kj})
         =v^k_k+t(v^k_k+v^k_j-2L),\\
 Q&\le 2L+(1+t)(2c_j-\rho_{jk})-c_j
         =v^j_k+t(v^j_k+v^j_j-2L).
\end{align*}
The subsequence is independent of $t$. At $t=0$ the second
bound gives $c_k\le v^j_k$, proving the desired domination
for every ordered pair. The first slope is nonnegative since
$Q\ge0$ for every $t$.

Put $b^m_i=1-v^m_i/(2L)$ for $m,i\in S$. Each vector sums to
one. The first slope gives $v^k_k+v^k_j\ge2L$, hence
$v^k_h\le 3-2L=2L$ at the remaining tip $h$. This proves all
off-diagonal signs. Also $v^h_h=c_h\le v^k_h$, proving the
diagonal signs. Thus these are probabilities.

The bound for $m=k$ also gives the bound for $m=h$. Thus
for every $m\in S$,
\begin{equation}\label{eq:raytest}
       Q\le v^m_k+t(v^m_k+v^m_j-2L)
          =(1+2t)G^k_S(y+t e_j)b^m .
\end{equation}
Indeed the constant increases weakly as $v^h_k\ge c_k=v^k_k$.
The slope is $2L-v^m_h$ because $\sum_i v^m_i=3$,
and $v^h_h=c_h\le v^k_h$. The identity follows from
\eqref{eq:raygrad}. We can
therefore choose $b=b_r$ to be any of the three probabilities,
or any convex combination, for all six rays simultaneously.

\subsection{From the rays to all widths}
Fix positive widths $x$ at any output $l\ne r$ and put
$f=G^l(x)$. Order the tips so that $f_k\le f_j\le f_h$.
Set $u=(f_j-f_k)/(2L)$, $w=(f_h-f_j)/(2L)$.
For $u>0$ take
\[
                  z=\frac{y+(w/u)e_j}{u+2w},\qquad g=G^k(z).
\]
Then $g_i=f_i-f_k$ on the tips by \eqref{eq:raygrad}.
Apply \eqref{eq:width} at $x,z$ and shift $f_k$. The positive
parts vanish on the tips. Every remaining common input has
positive width difference. In particular $f_r\le f_k+g_r$.
This argument includes $l=k$ with shift zero.
By \eqref{eq:raytest},
\[
                f_r\le f_k+g_S b=f_S b .
\]
At $u=0$ use $\epsilon>0$ in place of $u$ just in $z$.
The prices $g_j,g_h$ then exceed the desired differences by
$2L\epsilon$, so the same comparison works with at most that
error. Let $\epsilon\downarrow0$. At $l=r$ the assertion is
automatic. Passing to the finite face limits proves
Theorem~\ref{thm:laws}.
\section{The cost of a group}\label{sec:groups}

We need a bound on sets of any size in terms of one coordinate
of the substitution law. We derive the required price properties
from Lemma~\ref{lem:shear}. Intersecting submodularity also
appears in \cite{Source}.

\begin{lemma}[Two scales of widths]\label{lem:truncated}
For nonempty intersection,
$\delta(A\cap B)+\delta(A\cup B)\le\delta(A)+\delta(B)$.
Moreover, at output $k$ let $T$ be a set of inputs with
$G^k_i(x)\le b$ throughout $T$. At positive widths, or finite
boundary prices with finite derivatives,
\begin{equation}\label{eq:truncated}
        \delta(T\cup\{k\})\le
           1-\sum_{j\ne k}x_j(G^k_j(x)-b)_+ \qquad (b\ge0).
\end{equation}
\end{lemma}

\begin{proof}
First take positive widths and omit the output index and dummy
coordinate. Put $F(T)=\delta(T\cup\{k\})$ and multiply just the
widths in $T$ by $a\ge1$ to obtain $x^a$. Then
\begin{equation}\label{eq:scale}
                  P(x^a)=F(T)\log a+O_x(1).
\end{equation}
For $T=\varnothing$ this holds since $F(\varnothing)=0$ and
$x^a=x$. In this case \eqref{eq:truncated} follows immediately
from Euler's identity. For nonempty $T$ take lengths
$\lfloor Nx_i\rfloor$ at the base widths and use place value
$M=1+\sum_i\lfloor Nx_i\rfloor$. For the upper bound split every
enlarged input degree into its residue modulo $M$ and its quotient.
The low multiplication with lengths $M$ has price $\log N+O_x(1)$.
Only $T$ requires the high multiplication, with degrees at most
$\lceil a\rceil$. Interpolation uses a common diagonal of size
$1+|T|\lceil a\rceil$ on $T$ and the output. Substituting the
$M$th power of the variable on the high side and multiplying
locally at the output recovers the required tensor.

Conversely retain the original low lengths and allow high degrees
$0,\dots,q-1$ on $T$, with
\[
 q=1+\left\lfloor\frac{(a-1)\min_{i\in T}x_i}{2\sum_i x_i}\right\rfloor .
\]
For large $N$ we have $M\le2N\sum_i x_i$. Hence for $i\in T$,
\[
 (q-1)M\le\lfloor N(a-1)x_i\rfloor
           \le \lfloor Na x_i\rfloor-\lfloor Nx_i\rfloor ,
\]
where the first bound uses integrality of $(q-1)M$. The low total
degree is less than $M$, so the two output degrees are recovered
separately. The high multiplication restricts to a size $q$
diagonal by evaluation at $q$ distinct points and interpolation
of the inputs. Take $N\to\infty$ first at each fixed $a$ in
these two bounds to obtain \eqref{eq:scale}.

Increasing a group of widths produces no greater gain in $P$
after a disjoint group has been increased, by gradient
monotonicity and integration. Apply this to widths multiplied
by $a$ on two overlapping sets of inputs, starting with their
intersection enlarged. Divide by $\log a$ and pass to the
limit. Thus $F$ is submodular. Choosing $k\in A\cap B$ proves
the first assertion.

For $\lambda>1$ use \eqref{eq:width} with the same output,
widths $\lambda x,x^a$ and shift $b$. The positive parts vanish
on $T$. Off $T$ the width differences are positive, so
$G_j(x)/\lambda\le b+G_j(x^a)$. Let $\lambda\downarrow1$.
Thus $G_j(x^a)\ge(G_j(x)-b)_+$ off $T$. By Euler the derivative
of $P(x^a)$ with respect to $\log a$ is
$1-\sum_{j\notin T} x_jG_j(x^a)$, at most the right side of
\eqref{eq:truncated} for every $a>1$. The mean value theorem
and \eqref{eq:scale} give the bound on $F(T)$.
Approximation by $x+\epsilon\one$ preserves the upper threshold,
so the assertion passes to the boundary.
\end{proof}

\begin{proposition}[Overlap bound]\label{prop:overlap}
Fix a tip $i$ and a nonempty group $W$ of further sites.
If $\ell\le1-b_{ri}\le h$ throughout $W$, then
\begin{equation}\label{eq:overlap}
                        Z(D_{WW})\le\delta(W)\le h-\ell/4.
\end{equation}
\end{proposition}

\begin{proof}
At output $i$ and widths $y$, the entering prices on $W$ are
at most $2Lh$ by \eqref{eq:substitute}. Use this threshold in
\eqref{eq:truncated} to obtain $\delta(W\cup\{i\})\le h$.
Call the other two tips $j,k$. At output $k$ and widths
$y+t e_j$, \eqref{eq:raygrad} and \eqref{eq:substitute} give
a common upper bound on prices on $W\cup\{j\}$, namely
\[
                      b=\frac{2L(1+t(1-\ell))}{1+2t}.
\]
Retaining the excess at $i$ gives
$\delta(W\cup\{j,k\})\le1-2Lt\ell/(3(1+2t))$. Let
$t\to\infty$. By intersecting submodularity the two rates
sum to at least $\delta(W)+\delta(W\cup S)=\delta(W)+1$.
Apply \eqref{eq:restriction} if $\delta(W)>0$. Otherwise
monotonicity gives $D_{WW}=0$, proving the claim also in this case.
\end{proof}
\section{A single random assignment}\label{sec:assignment}

For calculations with a site $r\notin S$, suppress $r$ on
its rows and use primes for the next site $l\notin S$.
Use \emph{side units} for distances and write
\[
 x_i=D_{ri}/L,\qquad t=D_{rl}/L,\qquad
 g=(P_r(y)-C)/(2L),\qquad A=\one-a,\quad B=\one-b .
\]
Define $p=(a+b)/2$, $f=(a-b)/2$, so
$A=\one-p-f$ and $B=\one-p+f$. Applying
\eqref{eq:directed} at $y$ and Theorem~\ref{thm:laws} gives
\begin{align}
 x_i &\le \min(A_i+g,B_i-g)=1-p_i-|f_i-g|,\label{eq:tips}\\
 t &\le \min(A^\tr b'+g-g',\, (A')^\tr b+g'-g).
                                                     \label{eq:pair}
\end{align}
In particular $x_i\le1$ and $\sum x_i\le2$. The average
of the two upper bounds in \eqref{eq:pair} is
\[
               I+f^\tr f',\qquad I=1-p^\tr p'.
\]
With independent draws of laws $p,p'$ the separation
probability is only $I$.

\subsection{A permutation}
For each site choose a preferred tip maximizing $b_i$, breaking
ties arbitrarily. This gives three groups. Use a common cyclic
order $0,1,2$ to define
\[
        d_i=f_j-f_k \qquad ((i,j,k)\text{ cyclic}).
\]
Then $p_i\ge|f_j|+|f_k|$. Indeed $p_i\ge |f_i|=|f_j+f_k|$.
Also $p_i+d_i=1-a_k-b_j$ and $p_i-d_i=1-a_j-b_k$,
each at least $x_j+x_k-1\ge0$ by \eqref{eq:tips} in opposite
directions and the triangle inequality. Hence
\[
                   P(\lambda)=p+\lambda d,\qquad
                     \lambda\in\{-1,0,1\}
\]
are probability vectors. Here $P(\lambda)$ is a label law,
distinct from the polynomial profiles $P_k(x)$.

Give the groups a uniform random permutation of $-1,0,1$.
At site $r$ use the value $\lambda$ of its group. We will
arrange for $P(\lambda)$ to be the conditional label law given
the permutation, with independent randomness between groups.
The marginal $p$ covers all incident distances to tips by
\eqref{eq:tips}. For sites in different groups we get
\[
 \Pr(X_r\ne X_l)=1-p^\tr p'+d^\tr d'/3=I+f^\tr f',
\]
since $\E\lambda\lambda'=-1/3$ and
$d^\tr d'=3 f^\tr f'$ on the zero-sum plane. This covers the
pair by \eqref{eq:pair}. In the same group, sharing $\lambda$
gives $\E\lambda^2=2/3$. Before any further dependence the
separation probability would be $I-2f^\tr f'$.

\subsection{Within a group}
Cyclically rotate labels so the preferred tip is $0$.
Abbreviate $P=P(\lambda)$ and set
\begin{equation}\label{eq:signvector}
 \begin{aligned}
 w&=\min(8/25,P_0,1-P_0),\qquad u=P_1-P_2,\\
 \rho&=\operatorname{sign}(u)(|u|+w+P_0-1)_+,\qquad
 z=(w,-(w+\rho)/2,-(w-\rho)/2).
 \end{aligned}
\end{equation}
Here $w$ is a local amplitude. The choice of $\rho$ is the
point closest to zero in $[w-2P_2,2P_1-w]\cap[-w,w]$.
Thus $\sum z_i=0$ and $|z_i|\le P_i$.

Take jointly distributed fair signs in this group, independent
of the permutation. Given all signs and the permutation, use
independent draws from $q=P+\sigma_r z$. These are probability
vectors of conditional mean $P$. For two sites in the group set
\[
 J_*=\tfrac13\sum_{\lambda=-1}^1 z(\lambda)^\tr z'(\lambda)
     =\tfrac16\sum_{\lambda=-1}^1(3ww'+\rho\rho').
\]
Since $|\rho|\le w$, one has $0\le J_*\le 2(8/25)^2$.
Expanding agreement gives
\begin{equation}\label{eq:joint}
             \Pr(X_r\ne X_l)=I-2f^\tr f'-J_*\E\sigma_r\sigma_l .
\end{equation}
Our task is to find one joint law of signs for which this
is at least $t$ on every pair in the group.

At the end, copies of a site can either share its label or be
given independent final draws conditional on the same $q$.
Between different classes all probabilities just calculated
are unchanged and within a class the required distance is zero.
For rigidity we use independent final draws on the original
vertices, with tip labels deterministic.
\section{A joint law of signs}\label{sec:signs}

\begin{lemma}[Metric signs]\label{lem:sign}
Let $D$ be a finite Ptolemy pseudometric with $Z(D)\le d_*$
for $d_*>0$. There exist jointly distributed fair signs such that
\begin{equation}\label{eq:sign}
 -\E\sigma_r\sigma_l\ge \tfrac{58}{25}
             \big(\sqrt2 D_{rl}/d_*-1\big) \qquad(r\ne l).
\end{equation}
\end{lemma}

\begin{proof}
Rescale to $d_*=1$, so the diameter is at most one by
two-point tests. By separation of the downward closure of
the convex hull of negative sign products it suffices to
achieve the requested mean for each probability on pairs.
A common fair flip takes care of the marginals.

We give the four-point calculation. Write $d,e$ for the
lengths of two ordered pairs and put their cross distances
in a matrix $\left(\begin{smallmatrix}a&b\\ f&g\end{smallmatrix}\right)$
with the first pair indexing rows. Put
\[
 p=2de,\quad t=(a+b+f+g)/2,\quad
 V=-(a-b)(f-g)-(a-f)(b-g).
\]
We claim
\begin{equation}\label{eq:four}
 V+\tfrac{31}{10}p(t-1)\ge\tfrac{31}{20}(p-1)+\tfrac38(p-1)^2.
\end{equation}
Indeed put $v=(a-b-f+g)/4$, $s=(a+b-f-g)/4$,
$z=(a-b+f-g)/4$. Then $V=8v^2-4s^2-4z^2$ and
$de\le ag+bf=2(t^2/4+v^2-s^2-z^2)$ by Ptolemy. Also
$V\ge-d^2-e^2\ge-1-p^2/4$ by triangles and
$(1-d^2)(1-e^2)\ge0$. The Ptolemy bound gives
$p-t^2\le4(v^2-s^2-z^2)$, so both $p-t^2$ and $2(p-t^2)$
are at most $V$. Together these give
\[
              V\ge\max\{2(p-t^2),p-t^2,-1-p^2/4\}.
\]
Use this maximum in the difference in \eqref{eq:four}.
For fixed $0\le p\le2$, we have $t\ge\sqrt{p/2}$ by
triangles. The difference is concave on the two consecutive
intervals with endpoints $\sqrt{p/2},\sqrt p,1+p/2$, then
nondecreasing. The three endpoint checks are as follows.
\begin{itemize}
\item At $t=\sqrt{p/2}$, with $y=1-t$, forty times the
difference is $3-40y+(152-8y-60y^2)y^2$. The coefficient in
parentheses is at least $139$ on $[0,2/5]$, giving a positive
quadratic. It is at least $84$ on $[2/5,1]$, giving a
positive increasing quadratic there.
\item At $t=\sqrt p$ the difference is
$(t-1)^2[31(2t+1)/20-3(t+1)^2/8]$. The bracket is concave and
positive at $0,\sqrt2$.
\item At $t=1+p/2$ the difference is $(37p^2-32p+7)/40>0$.
\end{itemize}

Now draw the two pairs independently with uniform orientations
from the given law. Let $m=\sqrt2\,\E d$ and $T=2\E d^2$.
When $m\le1$ independent fair signs suffice. Otherwise bias each
edge by its length and let $\mu$ be the law of a uniform endpoint
under this bias. The two sampled endpoints have conditional mean
distance $t/2$ given the edges. In the original expectations
this gives $\E(pt)=2\E(p)\mu^\tr D\mu\le\E p$.
Since $\E p=m^2$ and $\E p^2=T^2$, \eqref{eq:four} yields
\[
                    \E V\ge\tfrac38 T^2+\tfrac45m^2-\tfrac{47}{40}.
\]
Next draw the second edge $(C,E)$ with bias proportional to
$e^2$. Given this draw choose independent signs with means
$(D_{rC}-D_{rE})/e$, then apply the common flip. The mean
negative product on the first edge is $\E V/T$ by exchangeability
of the two original draws. Indeed the bias cancels the denominator
$e^2$ and both products in $V$ have equal expectations. Since
$T\ge m^2$,
\[
 \frac{\E V}T\ge\tfrac38 T+\frac{4m^2/5-47/40}{T}
 \ge (m-1)\frac{(m+1)(47/40+3m^2/8)}{m^2}
 \ge\tfrac{58}{25}(m-1).
\]
The first lower bound increases in $T$ on this interval.
The final ratio decreases for $1\le m\le\sqrt2$ with value
$77(1+\sqrt2)/80>58/25$ at the far endpoint.
\end{proof}

\subsection{Choosing the blocks}
Resume the notation of Section~\ref{sec:assignment}. In each
preferred group partition the sites by the value of $B_0$
using nine ranges numbered $0,\ldots,8$ with endpoints
\begin{equation}\label{eq:bands}
 0,\quad 1/14,\quad .235,\quad .32,\quad .38,\quad .445,
       \quad .51,\quad .565,\quad .615,\quad 2/3.
\end{equation}
These exhaust the possibilities by preference. All ranges are
checked closed. Resolve ties once per site. Select one row of
Table~\ref{tab:mix} for the entire group, with probability
proportional to its weight. An integer mask $M$ selects range
$i$ when the $2^i$ bit is set. Each row specifies disjoint
blocks, independent of one another given the row.
\begin{itemize}
\item For a pair $(M,N)$ use one common fair sign on the
ranges in $N$ and its negative on the other ranges in $M$.
\item For a single mask $M$, let $\ell,h$ be the extreme
endpoints of the ranges it selects. Use Lemma~\ref{lem:sign}
on their union, with $d_*=h-\ell/4$ by Proposition~\ref{prop:overlap}.
An empty block needs no signs.
\item Use independent signs at all remaining sites.
\end{itemize}
For example, the first row gives opposite signs to ranges
0 and 1, and uses separate metric constructions for range 2
and the union of ranges 3 through 8.

\begin{table}[ht]
\centering
\caption{The 45 rows of the sign law, read down columns.
An integer specifies a block using Lemma~\ref{lem:sign};
a pair specifies a common sign with prescribed flips.
The total weight is $100002$.}\label{tab:mix}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rl@{\hspace{10pt}}rl@{\hspace{10pt}}rl}
\toprule
Weight&Blocks&Weight&Blocks&Weight&Blocks\\
\midrule
2689 & $(3,1)\; 4\; 504$ & 5843 & $32\; (479,31)$ & 807 & $(231,7)\; 280$ \\
12394 & $2\; (5,1)\; 504$ & 1167 & $(511,31)$ & 594 & $40\; 128\; (342,70)$ \\
1957 & $6\; 504$ & 2791 & $(3,1)\; 188\; 320$ & 3252 & $112\; (399,15)$ \\
1493 & $40\; (471,23)$ & 34 & $128\; (382,102)$ & 1199 & $252\; (258,2)$ \\
1872 & $(59,3)\; 68\; 384$ & 4736 & $(31,3)\; 480$ & 317 & $48\; (463,15)$ \\
898 & $(3,1)\; 508$ & 8793 & $(3,1)\; 28\; 480$ & 1048 & $4\; (123,3)\; 384$ \\
4156 & $(3,1)\; 60\; 448$ & 4722 & $(11,9)\; 20\; 480$ & 4380 & $6\; 128\; 376$ \\
1498 & $2\; 128\; (381,257)$ & 2412 & $(63,3)\; 448$ & 2561 & $40\; 80\; (391,7)$ \\
32 & $2\; 220\; (289,33)$ & 948 & $(7,5)\; 128\; 376$ & 204 & $(223,193)\; 288$ \\
1878 & $(127,113)\; 384$ & 5522 & $2\; 8\; (117,5)\; 384$ & 1196 & $2\; 188\; (321,65)$ \\
760 & $6\; (25,1)\; 480$ & 31 & $(255,15)\; 256$ & 1527 & $2\; (25,1)\; 128\; (356,100)$ \\
2 & $(143,129)\; 368$ & 1666 & $2\; 248\; (261,5)$ & 1853 & $14\; 496$ \\
6904 & $2\; (13,1)\; 496$ & 71 & $120\; (391,7)$ & 616 & $(9,1)\; (118,6)\; 384$ \\
642 & $4\; (11,9)\; 496$ & 130 & $56\; 64\; (391,7)$ & 450 & $2\; 188\; 320$ \\
3221 & $(3,1)\; 12\; 496$ & 482 & $4\; 128\; (379,99)$ & 254 & $40\; 64\; 128\; (279,7)$ \\
\bottomrule
\end{tabular}
\end{table}

For sites in ranges $i,j$, a row gives the following lower
bound on the negative sign product in expectation. It gives
zero for separate blocks or independent sites. Inside one
prescribed sign block it gives $1$ for opposite signs and
$-1$ for matching signs. In one metric block it gives
\[
             \tfrac{58}{25}\big(1.06066\,t/d_*-1\big),
\]
since $\sqrt2 L=3/\sqrt8>1.06066$. Average these affine bounds
over the rows, rounding each resulting coefficient down to a
multiple of $1/12600000$. Call the line $\alpha+\beta t$,
where $\beta\ge0$ and the dependence on $i,j$ is understood.
We therefore have
\begin{equation}\label{eq:line}
               -\E\sigma_r\sigma_l\ge K(t):=\max(-1,\alpha+\beta t).
\end{equation}

\begin{proposition}[Pair test]\label{prop:pair}
For all pairs of distinct further sites with the same
preferred tip, writing $J_*$ as in Section~\ref{sec:assignment},
\begin{equation}\label{eq:test}
        R_*:=t-1+p^\tr p'+2 f^\tr f'\le K(t)J_* .
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} given Proposition~\ref{prop:pair}]
Use the random assignment of Section~\ref{sec:assignment}
with this law of signs. The only pairs left there were within
a group. Equations \eqref{eq:joint}, \eqref{eq:line} and
\eqref{eq:test} give the required bound on all those pairs.
\end{proof}

\paragraph{Full support for the signs.}
For Theorem~\ref{thm:main} we can also give every sign pattern
on distinct representatives positive probability. In each group,
when the row of weight 1957 is chosen, replace its signs by
independent fair signs with probability $10^{-7}$. This row
has metric blocks with masks $6$ and $504$, with independent
signs on the remaining sites.
Within either block the lower bound from \eqref{eq:sign} is
multiplied by $1-10^{-7}$. The constant term increases and
$(1-10^{-7})3/\sqrt8>1.06066$, so the same affine line remains
valid. Other pairs in that row still have zero correlation.
Thus \eqref{eq:line} is unchanged as a bound. We use this
variant only in Section~\ref{sec:dominant}.
\section{Proof of the pair test}\label{sec:verify}

Use the notation of \eqref{eq:test}. A difficulty with
subdivision is that the desired inequality can be arbitrarily
close to equality at a tip. We first give a direct proof for
two sites in range zero. For exactly one such site we divide
out a vanishing scale. All variables used by the computer
proof are then bounded independently of the sites.

\subsection{Comparison along the two incident sides}
Write $s=1-p_0>0$ and normalize the small quantities by $s$,
\[
 \begin{gathered}
 X=x_0/s,\quad h=1-X,\quad L_j=(1-x_j)/s\quad(j=1,2),\quad
 w=L_1+L_2-1,\\
 U=(p_1-p_2)/s,\quad F=f_0/s,\quad V=(f_1-f_2)/s .
 \end{gathered}
\]
The $w$ here measures slack, separate from the amplitude in
\eqref{eq:signvector}. By triangles and \eqref{eq:tips},
$p_j/s\le L_j\le X\le1$ and $w,h\ge0$, $w+2h\le1$.
Also $|U|\le1$, $|V|\le w$ and $3|F|\le w+2h$. For the last
two bounds take differences in \eqref{eq:tips}, using
$3f_0=2(f_0-g)-(f_1-g)-(f_2-g)$.

Put $T=s+s'$, $H=ss'/T$. For $j=1,2$ put
$c_j=L_j+s(1-L_j^2)/2$, $C_*=\max_j(c_j+c'_j)$.
Use the point at fraction $H$ on the maximizing side from
$0$ to $j$. The distance $d$ to it from the first site satisfies
\[
   2sd\le s^2+d^2\le
            2s^2-2Hs c_j+H^2-(1-H)(s^2-x_0^2).
\]
Divide by $s$ and use $(s^2-x_0^2)/s\ge s-x_0$.
Add the corresponding inequality for the other site and use
$t\le d+d'$ and $H^2(1/s+1/s')=H$ to get
\begin{equation}\label{eq:incident}
 2(T-t)\ge H(2C_*-1)+(1-H)\big[(s-x_0)+(s'-x'_0)\big].
\end{equation}
Writing $W=w+w'$, $B_*=h+h'$ and $E=|U+U'|$, we have
$C_*\ge 1+\max(W,E)/2$, by averaging the two sums of $L_j$
and using $L_j\ge p_j/s$.

\subsection{Two sites in range zero}
Here $B_0=s(1+F)\le1/14$, so
\[
          s\le m=3/28,\qquad
          s\le1/14+(m/3)(w+2h).
\]
Since $|z_i|\le P_i$ and $\sum_i z_i=0$,
$|z^\tr z'|\le2(1-P_0)(1-P'_0)$, by bounding the preferred
term and then the sum of all other terms. Averaging gives
$J_*\le 2ss'(1+2VV'/3)$. Consequently
\[
 \begin{aligned}
       I-2 f^\tr f'-J_*&\ge T-ss' K_*,\\
       K_*&=\tfrac72+E/4+
          \tfrac13(w+2h)(w'+2h')+\tfrac73 ww'.
 \end{aligned}
\]
We used $2 f^\tr f'=ss'(3FF'+VV')$ and $UU'/2\le E/4$.
In $2TK_*$, bound $T$ on the constant term by
$1/7+(m/3)(W+2B_*)$ and on the rest by $2m$.
Using $ab\le(a+b)/2$ for $a,b\in[0,1]$, we get
\[
 2TK_*\le 1+mE+(1/4+16m/3)W+(1/2+4m/3)B_*
            \le1+\max(W,E)+B_*.
\]
Since $1/H-1\ge\max(1/s,1/s')$, the last term of
\eqref{eq:incident} is at least $HB_*$. Hence
$2(T-t)\ge H(1+\max(W,E)+B_*)\ge 2ss'K_*$. This proves
\eqref{eq:test} even with $K(t)$ replaced by $-1$.

\subsection{Affine tests for one site}
We give the analytic inequalities behind the verifier. All
subsequent distances use side units. At tips take $i,j,k$
distinct. Besides probability, preference, range, metric and
\eqref{eq:tips} constraints, we use three families of linear
inequalities in $A,B,x,g$.

\smallskip\noindent
\emph{Exponential tangents.}
For $(C_*,q)=(A_i,-g)$ or $(B_i,g)$,
\[
            2 C_*\ge x_i(1+v-v\log v)+2v q \qquad(v>0)
\]
by \eqref{eq:directed} and the tangent to the exponential
at $\log v$.

\smallskip\noindent
\emph{Two widths.}
First, if positive active widths are multiplied by factors
$\lambda_i>0$, then
\begin{equation}\label{eq:log}
       P_r(y\odot\lambda)\ge P_r(y)+
                             \sum_{i\in S}y_i G^r_i(y)\log\lambda_i .
\end{equation}
Indeed along $x_i(t)=y_i e^{t b_i}$ on $S$, $b_i=\log\lambda_i$,
let $\mu_i(x)=x_i G^r_i(x)$ for $i\in S$. Euler gives
$\sum_i\mu_i=1$ and common scaling leaves these masses unchanged.
Fix a threshold $c$ and put $A=\{i\in S:b_i\ge c\}$. Compare
$x=x(t)$ with $z=e^{-hc}x(t+h)$ for $h>0$, and put $u=\max(x,z)$
coordinatewise. Since $u$ agrees with $x$ off $A$ and with $z$
on $A$, gradient monotonicity gives
\[
 \mu_A(x)=1-\sum_{i\notin A}x_i G^r_i(x)
       \le 1-\sum_{i\notin A}u_i G^r_i(u)
       =\mu_A(u)\le\sum_{i\in A} z_i G^r_i(z)=\mu_A(z),
\]
where $\mu_A=\sum_{i\in A}\mu_i$ and sums are over the tips.
If $c_1<\cdots<c_m$ are the distinct levels of $b$, the derivative
of $P_r(x(t))$ is therefore nondecreasing, since it equals
\[
 c_1+\sum_{j=2}^m(c_j-c_{j-1})\,\mu_{\{i:b_i\ge c_j\}}(x(t)).
\]
Integrate from $0$ to $1$ to obtain \eqref{eq:log}.

Change the width at $i$ by a factor $\lambda>0$ and add $\tau\ge0$
at $j$. At output $i$ the height and gradient ignore the first
change. By \eqref{eq:raygrad} and \eqref{eq:substitute},
$G^i_r/(2L)\le H=(B_i+\tau b_k)/(1+2\tau)$ there. Write
\[
 a_*=\tfrac23 A_i,\quad b_*=\tfrac23 H,\quad
 c_*=x_i-a_*,\quad u_*=2(2/3+\tau)H-x_i,\quad
 E_*=2g+\tfrac23 A_j\log(1+3\tau)-\log(1+2\tau).
\]
By \eqref{eq:log}, \eqref{eq:ray} and \eqref{eq:directed},
\[
        u_*+b_*\lambda
             \ge x_i \exp((E_*+a_*\log\lambda)/x_i).
\]
At $\lambda\downarrow0$ we get $u_*\ge0$. For $m,n>0$
take $\lambda=m/n$, multiply by $n$, then use $e^v\ge1+v$
with $v=\log n+(E_*+a_*\log(m/n))/x_i$. This gives
\[
 E_*\le m b_*-(1+\log m)a_*+n u_*-(1+\log n)c_* .
\]
Holding $m$ fixed and letting $n\downarrow0$ shows $c_*\ge0$.
In particular at $\tau=0$ we get $3x_i\ge2A_i$ and
$4B_i\ge3x_i$.

\smallskip\noindent
\emph{Euler with a shorter input.}
Change just the width at $i$ by a factor $h\in(0,1)$. Write
$z=(2+h)/3$ for the total and $U_j=G^r_j/(2L)$ at the
changed widths for all tips $j$. Put $s_*=2 A_i/(3x_i)\le1$.
The tangent at the original width to $\exp(P_r/D_{ri})$
bounds this exponential from above by its original value
times $1+(h-1)s_*$. Its derivative can only increase as the
width decreases, by concavity. Thus
\[
 U_i\ge \frac{A_i}{1+(h-1)s_*},
 \qquad (P_r-C)/L\le2g+x_i\log(1+(h-1)s_*).
\]
For any $a\in[0,1]$ put $q=1+(h-1)a$ and
\[
  T_*=\frac{A_i+(3/2)(h-1)a^2x_i}{q^2},\qquad
  H_*=2g+x_i(\log q+1/q-1)+\frac{2(h-1)A_i}{3q}.
\]
Taking tangents at $a$ to $s/(1+(h-1)s)$ and
$\log(1+(h-1)s)$, respectively, gives $U_i\ge T_*$
and $(P_r-C)/L\le H_*$. Both other tip outputs have
$(P_j-C)/L=\log z+\tfrac13\log h$ by rescaling
\eqref{eq:ray}. Apply \eqref{eq:directed} from output $r$
to each of $j,k$ with exponential tangent at $\log v$.
Add and use Euler, $U_j+U_k=2-hU_i$. We obtain
\[
 z(2-hT_*)\ge\tfrac12(1+v-v\log v)(x_j+x_k)
                 +v(\log z+\tfrac13\log h-H_*)\qquad(v>0).
\]

The verifier uses exponential tangents at
$v=3/4,7/8,9/8,5/4$ and the two-width tests at
$\tau=0,.05,.125,.35$. The latter start with
\[
 (64m,64n)=(37,20),(52,32),(59,47),(64,64),(70,84),
             (79,108),(90,170)
\]
and admit additional positive integer numerators up to 1024.
The shorter-input tests use $v=1,.93$ and
$(100h,100a)=(65,82),(82,78),(92,73),(48,85),(75,84)$.

\subsection{Ordinary pairs}
Suppose both range indices are positive, ordering the sites
so $B_0\le B'_0$. From here until the near-tip case use
\emph{unscaled} coordinates
\[
          (s,U,F,V,x_0,x_1,x_2,g),\qquad
          s=1-p_0,\quad U=p_1-p_2,\quad F=f_0,\quad V=f_1-f_2.
\]
The first four determine $p,f$. Each coordinate is in $[-1,1]$
by \eqref{eq:tips} and the probability bounds. In addition to
the two eight-vectors use the sixteen cross products of the
first four entries at one site with those at the other,
$t,J_*$ and a variable $Z_*$ for a positive shortfall in
\eqref{eq:test}. One can take $0<Z_*\le1$ at most the shortfall
if a violation exists. Thus all 35 variables are in $[-1,1]$.
We impose only affine conditions on these variables, including
products of nonnegative forms on the first four entries
of opposite sites, such as bounds on $P_i(\lambda)$.
The actual products provide a valid lift of any counterexample.

For the distance take \eqref{eq:pair}, the triangle bounds
$|x_i-x'_i|\le t\le x_i+x'_i$ and
\[
                 0\le t\le (4B'_0-B_0)/3
\]
by Proposition~\ref{prop:overlap} on the pair and the two-point
quadratic test. For $\lambda=1,0,-1$ take
$v=s-\lambda V=1-P_0$ and $u=U-3\lambda F=P_1-P_2$.
On current intervals of $v,u$ bound $w=\min(v,1-v,8/25)$
below by a nonnegative secant and above by any argument,
and $|u|$ above by its secant. Since $\rho$ in
\eqref{eq:signvector} has magnitude at most $\min(|u|,w)$
and sign agreeing with $u$ when nonzero,
\[
 \begin{aligned}
       3ww'+\rho\rho'&\ge
            \max(2ww',\,3ww'+(uu'-|u||u'|)/2),\\
       3ww'+\rho\rho'&\le
            \min(4ww',\,3ww'+(uu'+|u||u'|)/2).
 \end{aligned}
\]
Apply these estimates with the preceding bounds to the sum
defining $6J_*$. Using just $2ww',4ww'$ and the amplitude
intervals also gives a constant interval $[j_0,j_1]$ for $J_*$.
When $t\in[t_0,t_1]$ a violation requires
\[
     Z_*\le R_*+J_*,\qquad
     Z_*\le R_*-(\alpha+\beta t_i)J_*-\beta j_i t
                         +\beta j_i t_i\qquad(i=0,1).
\]
Indeed $(t-t_i)(J_*-j_i)\ge0$ at both choices of endpoints,
and $\beta\ge0$.

\subsection{Affine geometric tests}
For any two tips $i,j$ and fraction $q\in[0,1]$ let $D_{ij}(q;r)$
be an upper bound on the distance of site $r$ to that point
of the side. Take a nonnegative secant minorant $S$ for
$\sqrt{1-v^2}$ on the current interval for $v=x_i-x_j$.
For every $b\ge0$ a valid choice is
\begin{equation}\label{eq:chord}
 D_{ij}(q;r)=\sqrt{1+b^2}\big((1-q)x_i+q x_j\big)
                     -b\sqrt{q(1-q)}\,S(v).
\end{equation}
Indeed squared distance is at most $a^2-c^2$, with
$a=(1-q)x_i+q x_j$ and $c=\sqrt{q(1-q)(1-v^2)}$.
For $a\ge c\ge0$, square to see
$\sqrt{a^2-c^2}\le\sqrt{1+b^2}\,a-bc$.
One can reverse the sign used for the interval variable $v$
by evenness. Alternatively $x_i+q$ always works. Use
$t\le D_{ij}(q;r)+D_{ij}(q;l)$ with separate choices of $b$.

For the second test suppose $s\in[l,h]$, $s'\in[u,v]$,
widening upper endpoints if necessary to give both intervals
length at least $.001$. Put
\[
 \begin{aligned}
 T&=s+s',\qquad H=ss'/T,\qquad w=2-x_1-x_2-s,\\
 \mu&=\max(0,1-\max(h,v)),\\
 Z&=2(T-t)-\widehat H-\mu[(s-x_0)+(s'-x'_0)].
 \end{aligned}
\]
Here $w\ge0$ by \eqref{eq:tips}. Lower bound $H$ by the
bilinear interpolant $\widehat H$ of its values at the four
corners, using zero at the origin. This is valid by separate
concavity. We have
\begin{align*}
 Z&\ge ss'/2+(1-h/2)\frac{u}{h+u}\,w+
                  (1-v/2)\frac{l}{v+l}\,w',\\
 (h+v)Z&\ge |U s'+sU'|.
\end{align*}
In fact \eqref{eq:incident} gives $Z\ge 2H(C_*-1)$,
since $\widehat H\le H$ and $1-H\ge\mu$.
Using $1-L_j^2\ge1-L_j$ and
averaging over $j$ gives
\[
       C_*\ge 1+T/4+(1-s/2)w/(2s)+(1-s'/2)w'/(2s').
\]
Use $H/s\ge u/(h+u)$ and its counterpart.
For the second estimate use
$C_*\ge1+|U/s+U'/s'|/2$.

\subsection{One site in range zero}
Keep the second site's coordinates unscaled. For the first
site return to normalized $U,F,V,X,L_1,L_2$ as at the start
of this section, and put $G=g/s$. These seven numbers all lie
in $[-1,1]$. Indeed $X\ge\max(L_1,L_2)\ge1/2$ and hence
$|G|\le |F|+1-X\le1/3+1/2$ by \eqref{eq:tips}. Substitute
\[
                 (s,sU,sF,sV,sX,1-sL_1,1-sL_2,sG)
\]
in each affine one-site inequality. If the constant at $s=0$
vanishes, divide by $s$. This remains valid for a previously
rounded inequality. For the two-width tangents at tip 0 with
$\tau=0$, we can divide before rounding. Also use
$1-\lambda V\ge|U-3\lambda F|$ by the two minor probabilities.
In the lifted variables the coordinate slot for $s$ and its
four cross products can be left unused.

The upper range constraint $s(1+F)\le1/14$ has a nonzero
constant at $s=0$. Use it separately to choose an integer
$9\le a\le14(1+F)\le1/s$, taking the floor of $14(1+F)$
at a certified lower bound for $F\in[-1/3,1/3]$.
Since $2s\le3/14<8/25$, the amplitude and imbalance of
\eqref{eq:signvector} are exactly $s(1-\lambda V)$ and
$s(U-3\lambda F)$. Thus use
\[
 H=J_*/s=\tfrac16\sum_\lambda
        \big[3(1-\lambda V)w'+(U-3\lambda F)\rho'\big]
                 \ \in[0,16/25]
\]
with the preceding lower estimates using the exact first
factor. The upper bound follows from $|\rho'|\le w'\le8/25$
and $\sum_\lambda(1-\lambda V)=3$. The eight sign lines
here have $\beta=0$ and $\alpha>0$, checked directly.

Put $T=(t-x'_0)/s$ so $|T|\le X$. Write
$(Y,u,h,v)=(s',U',F',V')$ in unscaled coordinates, and set
\[
 \begin{aligned}
 C_*&=-1+3Y/2+Uu/2+3Fh+Vv,&
 \eta&=(9Fh+3Vv)/2,\\
 \Delta&=G-F+3(FY-h)/2-(Vu-Uv)/2,&
 \theta&=(Y-x'_0)/s,\qquad \gamma=(g'-h)/s .
 \end{aligned}
\]
Then $R_*/s=T+C_*-\theta$. The two inequalities
\eqref{eq:pair} bound this quantity by
$\eta-|\Delta-\gamma|$, by expansion. In a violation choose
$0<Z_*\le1$ at most the shortfall divided by $s$, and write
$P_*=\alpha H+Z_*$. Since
$Y-x'_0\ge|g'-h|$,
\[
        \theta\pm\gamma\ge a(Y-x'_0\pm(g'-h)).
\]
The following necessary conditions eliminate both unbounded
variables $\theta,\gamma$,
\[
 \begin{aligned}
 A_*&=T+C_*-a(Y-x'_0)-P_*\ge0,\qquad B_*=\eta-P_*\ge0,\\
 A_*+B_*&\ge|\Delta-a(g'-h)|.
 \end{aligned}
\]
Indeed $A_*\ge\theta-a(Y-x'_0)$ and $B_*\ge|\Delta-\gamma|$.

Finally choose $i=1$ or 2, $q\in[0,1]$ and $\zeta=aq$.
At fraction $\zeta s$ from 0 toward $i$ the squared distance
from the first site divided by $s^2$ is at most
\[
      X^2-2\zeta L_i+\zeta^2+\zeta s(L_i^2-X^2)
                      \le X^2-2\zeta L_i+\zeta^2.
\]
For the second site use convexity from 0 to the point at
fraction $q$ with bound \eqref{eq:chord}. For $X\in[l_*,h_*]$
and any $\lambda>0$ the result is
\[
 T\le \frac{(l_*+h_*)X-l_*h_*-2\zeta L_i+\zeta^2+\lambda^2}{2\lambda}
                       +a\big(D_{0i}(q;l)-x'_0\big).
\]
We used the secant upper bound on $X^2$ and a tangent upper
bound on square root. This handles the whole range of $s$ at
once.

\subsection{Finite verification}
We describe the certificate and the acceptance test in the
accompanying \texttt{sign\_replay.py}. The code uses only
integers and rational numbers in the Python standard library.

Every row is a necessary affine inequality $G\ge0$ on variables
in $[-1,1]$. Scale the rows by $D_*=12600000$. To round,
replace variable coefficients by integers, add the sum of
absolute coefficient errors to the constant and round it up.
This gives an upper bound on the original affine form throughout
the box, so cannot exclude any true violation.
Secant inequalities are checked at both endpoints, using the
zero minorant if needed. Integer square roots round subtracted
factors in \eqref{eq:chord} down and the positive coefficient
up. In the bilinear lower interpolant one can round down
both the corner values and then the coefficients, since
$s,s',ss'\ge0$. In the bounds for $Z_*$ one can round
coefficients subtracted against $t,J_*\ge0$ down and added
constants up. For logarithms use reciprocals and powers of two
to reduce to $1\le x\le2$ and set $u=(x-1)/(x+1)$. Then
\[
 0\le\log x-2\sum_{k=0}^{13}\frac{u^{2k+1}}{2k+1}
                  \le \frac{2u^{29}}{29(1-u^2)} .
\]
Choose the end making the inequality weaker. For example
in the shorter-input test round the active height down and
$H_*,\log v$ up. Such choices use nonnegativity of the actual
distances and prices before coefficient rounding.

For a target row $Q$, use a list of rows $G_i$ and nonnegative
integer multipliers $n_i$ from the certificate. Let
$W_*=10^8$ and form $a=W_*Q+\sum_i n_i G_i$ in coefficient
notation. An upper bound for the scaled target is
\[
          \left\lceil\frac{a_{\rm const}+\sum_j|a_j|}{W_*}
                      \right\rceil ,
\]
where $j$ ranges over variable coefficients. A negative upper
bound on zero excludes a box. A nonpositive upper bound for
the scaled variable $Z_*$ excludes a violation.

The same rule bounds affine functions of one site before
forming pair inequalities. The ordinary list consists of the
three $1-P_0(\lambda)$, the three $P_1(\lambda)-P_2(\lambda)$,
the three cyclic differences of tip distances, and
\[
                 s,\ U,\ F,\ V,\ U-V,\ U+V,\ F-V,\ F+V.
\]
For a site in range zero replace the first six by
$1-\lambda V,U-3\lambda F$ in normalized coordinates and
the next four by $X,L_1,L_2,L_1+L_2$. Use normalized $U,F,V$
in the remaining entries. All entries lie in $[-2,2]$ with
the more specific bounds above. Inconsistent intervals are
empty. Single-site intervals, path bounds, products of affine
bounds, tangents and chord parameters may vary by node. The
replay checks the hypotheses on each chosen row.

For each ordinary range pair take the upper bound on $t$ from
the range endpoints and \eqref{eq:overlap}. Split at $3/4$
if necessary, making five upper intervals, for pairs
$17,18,28,38,48$. In each tree internal nodes split a
single-site affine function or the unscaled distance in an
ordinary pair. Both closed sides must pass. Leaves must have
a certificate as above. The search uses floating linear
optimization to suggest splits and multipliers. The proof
depends only on valid rows and the integer acceptance tests.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Cases & Trees & Nodes & Leaves\\
\midrule
Exactly one range zero &8&4,176&2,092\\
Ordinary pairs through $3/4$ &36&404,226&202,131\\
Upper intervals &5&103&54\\
\midrule
Total &49&408,505&204,277\\
\bottomrule
\end{tabular}
\end{center}

All the indicated trees passed the integer checks. The analytic
case and the trees exhaust the unordered range pairs, proving
Proposition~\ref{prop:pair}.

\paragraph{Reproducing the calculation.}
Download the release asset \texttt{equilateral-certificates.zip} at
\begin{center}
\footnotesize\url{https://github.com/FriendMachine/research-equilateral-merge/releases/tag/v1}
\end{center}
It contains all 49 trees, the integer checker, tests on damaged
inputs and a separate search program. The automatic source
archives omit the trees. The SHA-256 digest of the release asset is
\begin{center}
\footnotesize\ttfamily
f2e222cc39c02630dbf6d4036664c6b0d79c9c20a58f73d4e2ef17788965d87e
\end{center}
Use Python 3.10 or later with assertions enabled. In the extracted
\texttt{equilateral-certificates/} directory run
\mbox{\texttt{python3 -B sign\_replay.py proof}}.
This must give a complete replay with the
totals above. The checker also verifies the masks, the eight
constant lines for pairs $0,j$ with $j>0$, and the finite sums
of Section~\ref{sec:rigid}. No numerical solver is needed.
\section{Rigidity and the semidefinite comparison}\label{sec:rigid}

Use independent final draws on the original vertices. Define
$m_r=1-\max_i p_{ri}$, taking point masses at tips and copies
of tips, so $m_r\ge\min_i D_{ri}/L$. In preferred group $H$,
locally numbered with preferred label 0, write the perturbation
for $\lambda=0$ as $z_r=(a_r,-u_r,-v_r)$, with nonnegative
$a_r=u_r+v_r$ and $u_r,v_r$. In this section $a_r$ is a scalar.
Since the preferred coordinate of the substitution law is at
least $1/3$, we have $p_{r0}\ge1/6$. Thus
\begin{equation}\label{eq:amp}
    a_r=\min(p_{r0},1-p_{r0},8/25)\ge (2/7)m_r ,
\end{equation}
using $m_r\le2/3$ and $m_r\le(1+p_{r0})/2\le7p_{r0}/2$.

\subsection{Two facts about the fixed law}
First, for any two sites of one group,
$\E\sigma_r\sigma_l\ge-11/16$. To check, for each range pair
sum the row weights times the exact sign product within a
prescribed block, $-1$ within a metric block and zero otherwise.
Over the 45 range pairs the minimum of this sum plus the total
weight $N=100002$ is $31756>5N/16$. The bound also holds for
copies with the same sign.

Second, for a random row $R$ in Table~\ref{tab:mix}, take
the first prescribed sign block from left to right in that row,
if present. Thus at weights $1527$ and $616$ we take $(25,1)$
and $(9,1)$ respectively. Let $s_R$ be its
nine entries $1,-1$ on the indicated sides and zero elsewhere,
using all zeros for a row without such a block. Then
\begin{equation}\label{eq:proj}
             \E(s_R^\tr b)^2\ge(\one^\tr b)^2/1600
                       \qquad(b\ge0).
\end{equation}
Indeed take $v=(227,257,203,66,193,79,145,376,389)^\tr$ and
put $d_R=s_R^\tr v$, $h_R=d_R/50$. Direct addition gives
\[
 N\E d_R^2=249353661<2500N,\qquad
 N\min_i\E[d_R s_{Ri}]=125051>5N/4 .
\]
Thus $\E h_R^2\le1$ and $\E[h_Rs_{Ri}]\ge1/40$. Apply Cauchy
to $\E[h_R s_R^\tr b]\ge\one^\tr b/40$.

\subsection{Changing the tripod}
For any labeling let $Y_i$ be the weight between the two colors
other than $i$ and $T=\sum_iY_i$. We claim
\begin{equation}\label{eq:tilt}
       T(L_3(w)-3T/4)\ge\tfrac38\|Y-(T/3)\one\|^2 .
\end{equation}
Suppose $T>0$, the zero case being immediate. Write
$v=Y/T-\one/3$ and $b=\|v\|^2\le2/3$. Use on the pair opposite
$i$ the distance $(3/4+(9/16)v_i)/(1+3b/16)$. The numerators
belong to $[9/16,9/8]$, sufficient for the triangles.
At any probability $\one/3+u$, we have $\sum_i u_i=0$,
so $u_i^2\le2\|u\|^2/3$ by Cauchy on the other two coordinates.
Thus $\sum_i v_i u_i^2\le\|u\|^2/3$. Expanding the quadratic
test for the numerator gives
\[
  1-\tfrac32\|u\|^2-\tfrac34v^\tr u+\tfrac94\sum_i v_i u_i^2
       \le 1+\tfrac3{16}b-\tfrac3{16}\|2u+v\|^2 .
\]
The tripod is feasible and its score divided by $T$ is
$(3/4+9b/16)/(1+3b/16)\ge3/4+3b/8$, proving \eqref{eq:tilt}.

Use the assignment of Theorem~\ref{thm:main}, put $C=C_3(w)$
and $g=L_3(w)-3\E T/4$. Add to \eqref{eq:tilt} the bound
$(1-T)(L_3(w)-3T/4)\ge3(C-T)^2/4$ from $T\le C\le1$
and $L_3(w)\ge3C/4$. Thus
\begin{equation}\label{eq:yvariance}
 \E\|Y-(C/3)\one\|^2=
 \E\|Y-(T/3)\one\|^2+\tfrac13\E(C-T)^2\le\tfrac83 g .
\end{equation}

\subsection{What a small gap forces}
Condition on a group $H$ receiving scalar zero. All marginal
rows are still $p_r$, since the other two groups are equally
likely to receive either remaining scalar. Write
\[
 m_{ri}=\sum_l w_{rl}p_{li},\qquad B_r=u_rm_{r2}+v_rm_{r1},
 \qquad B_H=\sum_{r\in H}B_r,\quad S_H=\sum_{r\in H}a_rd_r .
\]
Let $B,S_*$ be the respective sums of $B_H,S_H$ over
the three groups. Use $b_H$ for the nine-vector of the
sums of $B_r$ over each range in $H$.

Let $R$ be the row chosen for $H$ and $\sigma$ the fair sign of
its first prescribed block, using an independent sign if absent.
Write $H$ in conditioning for the group event. Then
\begin{equation}\label{eq:signed}
       \E[\sigma(Y_0-C/3)\mid H,R]=-s_R^\tr b_H .
\end{equation}
Indeed, in range $i$ the change of the probability row proportional
to $\sigma$ is $s_{Ri}z_r$. Multiply by the marginal probabilities
of the opposite minor colors at the neighbors. If both endpoints
use this sign, both linear terms contribute and the quadratic
term disappears by $\E\sigma^3=0$. The remaining signs are
independent of $\sigma$ and the final draws are conditionally
independent. This also handles copies. Bound the square of
\eqref{eq:signed} by the conditional second moment of
$Y_0-C/3$. The three group events are disjoint, each with
probability $1/3$. Using the corresponding coordinate on each
event, \eqref{eq:yvariance} and \eqref{eq:proj} give
\begin{equation}\label{eq:Bsq}
           \tfrac83 g \ge
          \tfrac1{3\cdot1600}\sum_H B_H^2
                 \ge \tfrac{B^2}{9\cdot1600}.
\end{equation}

\subsection{Recoloring}
Again condition on $H$, averaging over its schedule.
Put $\kappa=1/512$ and $\rho=5/16$. For every $r\in H$ put
$\xi_r=(-a_r,2v_r-u_r,2u_r-v_r)$. Replace the conditional row
$p_r+\sigma_r z_r$ by
\[
  (1-\kappa)(p_r+\sigma_r z_r)+\kappa(p_r+\xi_r).
\]
This is a mixture of probabilities since $a_r\le p_{r0}$,
$u_r\le p_{r1}$ and $v_r\le p_{r2}$. Keep independent final
draws given these rows. For a neighbor outside $H$, use
$a=u=v=0$ in the calculation. Its marginal is unchanged and
it is independent of each site in $H$ given the group event.

On an incident edge denote the quantities at the other endpoint
by primes. Set $b=up'_2+vp'_1$, $b'=u'p_2+v'p_1$ and
$c=\E[\sigma_r\sigma_l\mid H]\ge\rho-1$, taking $c=0$ for an
outside neighbor. Since $-\xi^\tr p'=a-3b$, the gain in
separation probability is
\[
  \kappa(a+a'-3(b+b'))+
      (2\kappa-\kappa^2)c\, z^\tr z'-\kappa^2\xi^\tr\xi'.
\]
We have $0\le z^\tr z'=aa'+uu'+vv'\le ap'_0+up'_1+vp'_2=a-b$,
and likewise $z^\tr z'\le a'-b'$. Also
$\xi^\tr\xi'=6(uu'+vv')-3(uv'+vu')\le6aa'\le a+a'$
by the cap $8/25$. Hence the gain is at least
\[
 \kappa\big[(\rho-\kappa)(a+a')-(2+\rho)(b+b')\big].
\]
Summing with weights gives $S_H$ from $a+a'$ and $B_H$ from
$b+b'$. Average over the three group events and use
$L_3(w)\ge3C/4$ for the recolored words. This gives
\[
 g\ge\frac{\kappa}{4}
     \big[(\rho-\kappa)S_*-(2+\rho)B\big].
\]
For $B\le2S_*/15$ this gives $g\ge S_*/2^{20}$ since
$\rho-(2+\rho)2/15=1/240\ge2\kappa$.
Otherwise use \eqref{eq:Bsq}. Since $S_*\le16/25$, in
both cases
\[
  L_3(w)-w\cdot D\ge g\ge
  \frac{(2/15)^2}{24\cdot1600}S_*^2
        \ge \frac{1}{26\,460\,000}\Big(\sum_r d_rm_r\Big)^2
\]
by \eqref{eq:amp}. This proves \eqref{eq:gap}. At equality,
nonisolated vertices must be copies of tips, so their tip
coloring attains the maximum by \eqref{eq:graph}. Its three
loads agree by \eqref{eq:tilt}. This proves
Theorem~\ref{thm:rigidity}.

\subsection{A quantitative SPN statement}
Write $J$ for the all-ones matrix. A symmetric matrix is SPN
if it is the sum of a positive semidefinite matrix and a
symmetric entrywise nonnegative matrix \cite[Problem~8.1]{Spectral}.

\begin{corollary}\label{cor:spn}
Under the hypotheses of Theorem~\ref{thm:main}, with
$B_{rl}=(3p_r^\tr p_l-1)/2$, we have
\[
       J-2D-B-\frac{81}{136}\operatorname{diag}(m)
                      -\frac{mm^\tr}{78400}\quad\text{is SPN}.
\]
In particular one may omit $B$ and replace $m_r$ by
$\min_i D_{ri}/L$.
\end{corollary}

\begin{proof}
Take unit vectors $e_i$ meeting at angles $120^\circ$.
Write $V_r=\sum_i q_{ri} e_i$ using the final conditional
probabilities, and let $G$ be the Gram matrix of these random
vectors in $L^2$. Projection onto constant vectors gives Gram
matrix $B$. For $r\ne l$, conditional independence gives
$G_{rl}=1-2L\Pr(X_r\ne X_l)\le1-2D_{rl}$.

We bound the diagonal slack. Put $\gamma(p)=1-\|p\|^2$.
Averaging over the permutation gives
\begin{equation}\label{eq:impurity}
      \E\gamma(P(\lambda))=1-\|p\|^2-2\|f\|^2
                     \ge\tfrac34(1-\max_i p_i).
\end{equation}
To see this, sort $p$ as $x\ge y\ge z$ and, independently,
the absolute entries of $f$ as $u,u-v,v$. This form follows
from $\sum_i f_i=0$, and $0\le2v\le u$. By Section~\ref{sec:assignment},
$p_i\ge\sum_{j\ne i}|f_j|$. Sorting the two
sides gives $x\ge2u-v$, $y\ge u+v$ and $z\ge u$.
Define seven nonnegative slacks by
\[
 (h_1,\dots,h_7)=(x-y,y-z,z-u,u-2v,v,y-u-v,x-2u+v).
\]
Using $x+y+z=1$, four times the difference between the middle
and right sides of \eqref{eq:impurity} expands to
\[
    2h_1(3h_3+2h_6)+h_2(9h_3+h_6+h_7)+6h_3^2+2h_4(6h_5+h_6+5h_7)+24h_5h_7 .
\]

For $P=P(\lambda)$ write $P_0$ for the preferred coordinate.
The perturbation $z$ of \eqref{eq:signvector} has positive and
negative masses both equal to $w\le\min(P_0,1-P_0,8/25)$. Thus
\[
 \gamma(P)\ge2P_0(1-P_0)\ge2w(1-w),\qquad
 \|z\|^2\le2w^2\le(8/17)\gamma(P).
\]
Averaging over fair signs gives
$1-G_{rr}=\tfrac32\E\gamma(q_r)\ge(81/136)m_r$.

Finally take the group $H$ receiving scalar zero, with
$R,\sigma$ as in \eqref{eq:signed}. Set $U=\sigma e_H h_R$,
where $e_H$ is the preferred unit vector and $h_R$ was defined
after \eqref{eq:proj}. This has mean zero and $L^2$ norm at
most one. For $r$ in range $i$ only the event of its own group
receiving zero contributes to the inner product, by independence
given the permutation. On that event the perturbation along the
preferred unit vector has coefficient $3a_r/2$. Hence
\[
 \omega_r=\E\langle V_r,U\rangle
    =\tfrac13\cdot\tfrac32 a_r\,\E[h_Rs_{Ri}]
               \ge a_r/80\ge m_r/280.
\]
At tips $\omega_r=m_r=0$. By Cauchy applied to linear combinations
of $V_r-\E V_r$ against $U$, the matrix $G-B-\omega\omega^\tr$
is positive semidefinite. Also $\omega\omega^\tr-mm^\tr/78400$
is entrywise nonnegative. This proves the corollary.
\end{proof}

For any probability $\pi$ on the sites, put
$e=1-2\pi^\tr D\pi$ and $\bar p=\sum_r\pi_r p_r$.
Corollary~\ref{cor:spn} yields
\[
       e\ge\tfrac32\|\bar p-y_S\|^2+
               \tfrac{81}{136}\sum_r\pi_r^2m_r+
                            \big(\tfrac1{280}\sum_r\pi_r m_r\big)^2 .
\]
In particular the uniform tip law is the unique maximizing
probability in \eqref{eq:zhou} after identifying zero distances.
Transport $\pi$ first to the tips according to $p_r$ at cost
at most $L\sum_r\pi_r(1-\|p_r\|^2)\le2L\sum_r\pi_r m_r$
by \eqref{eq:tips}. Rebalancing among the tips costs at most
$L\sqrt3\|\bar p-y_S\|/2$. Thus the transportation distance
to the uniform tip law for cost $D$ is at most $421\sqrt e$.
\section{A sharp converse for score bounds}\label{sec:converse}

We quantify the converse in Section~1. This argument is independent
of the spectral inputs and the computer-assisted pair test.

\begin{proposition}\label{prop:converse}
Let $D$ be any real symmetric table with zero diagonal on a finite
set with three specified tips. Write $P(D)=D_{01}+D_{12}+D_{02}$.
Suppose for some $\epsilon\ge0$ and every nonnegative weighting of
total one, $w\cdot D\le L_3(w)+\epsilon$. If
\[
       9/4-P(D)+3\epsilon\le s^2,\qquad 0\le s\le1/6,
\]
there is a joint assignment of the sites to the three tips,
fixing the tips, such that
\[
            D_{rl}\le L\Pr(X_r\ne X_l)+\epsilon+s-s^2 .
\]
At $P(D)=9/4$ and $\epsilon=s^2/3$ this error is optimal
over metric tables, even with $Z(D)\le1$.
\end{proposition}

\begin{proof}
Consider one feasible merge $M$. Write $\Delta=9/4-P(M)$,
nonnegative by the uniform quadratic test. For one side $d$ of
the tip triangle and the sum $u$ of its other two sides, put
masses $u/2,u/2$ at the ends of $d$ and $u-d$ at the other
tip. They are nonnegative by the triangle inequality. The
homogeneous quadratic test reads
$u^2(2u-d)\le(2u-d)^2$. Thus $u^2\le2u-d$, also true at
$u=0$. Equivalently,
\[
             (d-L+\Delta)^2\le\Delta.
\]
Fix $0<h\le1/6$. We can choose a random coloring fixing the
tips with distance table $A_{rl}=L\Pr(X_r\ne X_l)$ such that
\begin{equation}\label{eq:penalty}
         2h(M_{rl}-A_{rl})\le(1-2h)\Delta+h^2
                                  \quad\text{for every pair}.
\end{equation}
If the tips have distinct labels, relabel to fix them. The
inequality follows by completing the square above. Otherwise
$\Delta\ge1/4$ since a feasible distance is at most one by the
two-point test. Fix the tips and give every other site an
independent uniform label. Then $M_{rl}-A_{rl}\le1/2$,
sufficient since $h\le(1-2h)/4$.

For a weighting $w$ of total one, let $C$ be the largest score
for a coloring fixing the tips and using distance $L$.
Multiply $w$ by $2h$, then add $1-2h$ to each tip edge.
Use a maximizing merge for this weighting of total $3-4h$.
By the score hypothesis and \eqref{eq:penalty},
\[
 2h(w\cdot D-C-\epsilon)
     \le(1-2h)(9/4-P(D)+3\epsilon)+h^2 .
\]
Take $h=s$ if positive. Otherwise divide by $2h$ and let $h$
tend to zero. Finite separation as in Lemma~\ref{lem:sign}
gives one law for all pairs.

For sharpness, take the three tip distances equal to $L$,
add two sites at distance $1/2$ from each tip, and give them
mutual distance $L+s-2s^2/3$. This is a metric satisfying
$Z(D)\le1$, by conditioning on the two parts since their cross
distances are $1/2$ and both restrictions pass the quadratic test.
Use the tripod of sides
$d=L+s-s^2$ and $u/2,u/2$ with $u=3/2-s$. To see feasibility, fix the total
mass on the ends of $d$. The quadratic form is maximized
by splitting evenly. With mass $t$ at each end its value is
$4ut-4(2u-d)t^2=1-(1-2ut)^2$. Place the two further
sites at the ends of $d$ and permute the tips uniformly. The
mean distances on tip edges are $L-s^2/3$, and the cross
distances average $(d+u/2)/3\ge1/2$. Thus the score hypothesis
holds. The further pair forces error at least $s-2s^2/3$.
These examples fail Ptolemy, so leave sharpness under the
spectral assumptions open.
\end{proof}
\clearpage
\section{When a triangle has three large weights}\label{sec:dominant}

We now determine graph exponents in a regime where a maximizing
spectral point need not have an exactly equilateral triple.
Write $\Lambda$ for a weighting supported on the three edges of
$S$. In particular $\Lambda=\lambda K_S$ adds $\lambda$ to
each of these edges.

\begin{theorem}[Dominant triangle]\label{thm:dominant}
Assume the inputs of Section~\ref{sec:inputs} over the fields
$F$ under consideration, their prime subfields and $\mathbb Q$.
Fix a finite vertex set, three vertices $S$ and nonnegative
weights $w$ on the pairs. There are constants $\eta>0$ and
$\lambda_0>0$, independent of the field $F$, such that
\[
        \Gamma_F(w+\Lambda)=L_3(w+\Lambda)
\]
whenever $\lambda\le\Lambda_{ij}\le(1+\eta)\lambda$ on the
three edges of $S$ for some $\lambda\ge\lambda_0$.
Consider colorings fixing the tips in $S$. For a coloring let
$b_{ij}$ be the total original weight between colors $i,j$,
and put $a_{ij}=\Lambda_{ij}+b_{ij}$. The common value is
\begin{equation}\label{eq:formula}
       \max_{\text{such colorings}}\;
       \frac14\left(\sum_{i\in S}\sqrt{\frac{a_{ij}a_{ik}}{a_{jk}}}\right)^2,
        \qquad \{i,j,k\}=S .
\end{equation}
One may restrict to the colorings maximizing the original
crossing weight among those fixing the tips.
\end{theorem}

The same field hypotheses apply throughout this section.
We give no numerical values for the constants. For comparison,
\cite[\S7.2, Theorem~34]{Wang} gives open sets of exact weights
using distinguished vertices and treats asymptotics for a
single increasing edge.

\subsection{A property of equality at contact}

At tight equilateral contact call a vertex anchored if it
coincides with a tip, and write $U$ for the remaining vertices.
Let $C_S$ be the maximum three-cut weight for $w$ among colorings
fixing the three tips. Suppose
\[
                              w\cdot D=L C_S .
\]
Then $U$ is independent in the positive-weight graph. Each
vertex of $U$ has equal total weight to the three anchored classes,
and every extension of the anchored colors attains $C_S$.

Use the full-support variant of Theorem~\ref{thm:main} at the
end of Section~\ref{sec:signs}. Make independent final draws
on the original vertices.

Condition on the permutation and signs. Every word of positive
probability must attain $C_S$, and each positive-weight edge
must be covered with equality in expectation. For any two
vertices of $U$ there is a conditioning of positive probability
in which both final rows are nonconstant, meaning that both allow
at least two colors. Indeed $P(0)=p$ is nonconstant by
\eqref{eq:tips}. At least one of $P(1),P(-1)$ is also nonconstant.
Otherwise they are two different point masses, so at the omitted
coordinate $i$ we have $p_i=d_i=0$. The bound
$p_i\ge |f_j|+|f_k|$ then gives $f=0$, a contradiction.
Use zero for the first group and, if needed, a suitable remaining
scalar for the second. Any nonconstant $P$ gives a nonconstant
final row for at least one sign, since two different point
masses would require amplitude $1/2>8/25$. Copies can use the
same sign.

The two supports therefore share a color. Allow this color
and one alternative at each vertex, fixing all other labels.
The mixed difference of the four scores is zero, whereas the
edge between the two vertices would contribute a nonzero
multiple of its weight. Thus that weight vanishes. Finally
every color in the support of $p_r$ at $r\in U$ must minimize
the incident weight to that anchored class. If $p_{ri}=0$
and that weight were positive, equality on its edges would give
$x_i=1$. But $x_j+x_k=1$ by the triangle and
\eqref{eq:tips}. Thus $r$ lies in the interior of side $jk$
and $x_i^2\le1-x_jx_k<1$ by comparison. It follows that the
three incident weights agree, including when the minimum is
zero. This proves the property.

\subsection{Proof of Theorem~\ref{thm:dominant}}

We prove more for a fixed vertex set. Let the weights range
over a compact family on which the set of maximizing colorings
fixing the tips is constant. We will obtain the same constants
for this entire family.

It suffices to consider sequences with $\lambda\to\infty$ and
$\Lambda_{ij}/\lambda\to1$ on $S$. Indeed, if the conclusion
failed we could take $\lambda\ge n$ and $\eta=1/n$ in the
$n$th counterexample. Pass to a subsequence on which
$w\to w^0$ in this family.

For any three positive coefficients
$a_{ij}$ put $v_i=\sqrt{a_{ij}a_{ik}/a_{jk}}$,
so $v_i v_j=a_{ij}$. The homogeneous quadratic test bounds
the tripod objective by $(\sum v_i)^2/4$. When
$a_{ij}/\lambda\to1$ this is eventually attained. Indeed the
proportions $\pi_i=v_i/\sum v_j$ approach $1/3$. Set
$R_{ij}=(1-2\pi_k)/(4\pi_i\pi_j)$ for $i\ne j$.
This is near equilateral and $R\pi=\one/2$. A tripod has
nonpositive quadratic form on the zero-sum plane, since there
it equals $-2\sum_i r_i x_i^2$ for arms $r_i$.
Thus $Z(R)=1$. This proves the lower bound in
\eqref{eq:formula} for every indicated coloring.

Along a sequence of counterexamples take maximizing spectral
points, whose scores must then exceed even the maximum in
\eqref{eq:formula} restricted to original maximizers of $C_S$.
Denote the tables by $D$, suppressing the sequence index. Apply
the preceding tripod argument to the three coefficients
$\Lambda_{ij}$ alone, with optimum $M$. Then
\[
     \Lambda\cdot D\le M,\qquad
     \Lambda\cdot D+w\cdot D>M+LC_S+o(1).
\]
The second inequality uses the optimal tripod for $\Lambda$
on any fixed coloring attaining $C_S$. It converges to the
equilateral tripod. Since $M/\lambda\to9/4$ and $w\cdot D$
is bounded, the perimeter $P(D)$ converges to $9/4$.

Pass to a limiting spectral table $D^0$. For clarity, even
with varying fields such a subsequence exists, as observed
in \cite[\S7.1]{Wang}. Restrict each spectral point to tensors
over the prime subfield, keeping its wire values. At fixed
characteristic use diagonal extraction on the countably many
finite arrays over that field. Each value is bounded by a
rank bound depending on the dimensions. Along characteristics
tending to infinity do this on rational arrays reduced modulo
the primes, ignoring the finitely many bad denominators for
each array. Every tensor sum, product and local restriction
over $\mathbb Q$ is respected after reduction for all sufficiently
large primes for that relation. Thus the limiting evaluations
form a normalized spectral point over $\mathbb Q$ or a fixed
$\mathbb F_p$, where the inputs of Section~\ref{sec:inputs}
are assumed as well.

The uniform tip law at the limit is tight, forcing all three
sides to equal $L$ by first variation. Theorem~\ref{thm:main}
and the last display give $w^0\cdot D^0=L C_S(w^0)$. Use the
anchored classes and $U$ of this limit for the entire subsequence.
For an anchored vertex $r$ of color $i$ put $a_r=D_{ri}$,
which tends to zero. Pass to a subsequence with the order of
the $a_r$ fixed, breaking ties by a fixed vertex order. Thus
the choices below based on this order and $w^0$ are fixed as well.

\subsubsection*{Choosing vertices to leave in place}
First use weights $w^0$ to make the choices.
For each anchored vertex $r$ outside $S$ with color $i$,
let $I_r$ be its total weight
to its own anchored class, $B_{rj},B_{rk}$ the totals to
the other classes and $u_r$ its total to $U$.
Giving every vertex in $U$ color $i$ and then testing either
change at $r$ gives
\begin{equation}\label{eq:localorder}
                I_r+u_r\le m_r:=\min(B_{rj},B_{rk}).
\end{equation}
Call $r$ free if $u_r=0$ and $I_r=B_{rj}=B_{rk}$. Two free
vertices of different colors have zero mutual weight. Otherwise
exchanging their colors would improve the score by twice this
weight, since each single change preserves it.

Go through the free vertices in nonincreasing order of $a_r$,
selecting a vertex if it has no positive edge to any previously
selected one. Write $J$ for the selected set and $N$ for the
anchored vertices outside $S\cup J$. Each unselected free
vertex has a selected neighbor of the same color at least as
far from its tip. Fix one such neighbor for each of them.
The vertices in $T=U\cup J$ form an independent
set, and every coloring of $T$ with the other colors unchanged
is optimal for the original three-cut problem fixing the tips.

Return to the sequence of weights $w$. Every such coloring is
still optimal. Taking mixed differences as before shows that
$T$ is still independent, and each $z\in T$ has the same
incident weight $b_z$ to each remaining anchored class.
Use the actual weights $w$ in $I_r,B_{rj},B_{rk},m_r,u_r$
from now on. Inequality~\eqref{eq:localorder} remains valid.
The term \emph{free} continues to refer to the choice at $w^0$.

\subsubsection*{Collapsing the vertices in $N$}
Send just $N$ to their tips, keeping all of $T$ in place.
The resulting score including the added triangle is
\begin{equation}\label{eq:collapse}
    C=\sum_{i<j\in S}(\Lambda_{ij}+c_{ij})D_{ij}
               +\sum_{z\in T} b_z\sum_{i\in S} D_{zi},
\end{equation}
where $c_{ij}$ counts the original weight between the remaining
anchored classes. Put $B=\sum_{z\in T}b_z$.

Put $l_{ij}=(\Lambda_{ij}+c_{ij})/\lambda$ and relabel so
$l_{12}\le l_{01}\le l_{02}$. Compare to the coloring putting
all of $T$ at 0, which attains $C_S$. Use normalized coefficients
\[
    v_0v_1=l_{01}+B/\lambda,\qquad
    v_0v_2=l_{02}+B/\lambda,\qquad
    v_1v_2=l_{12} .
\]
Then $v_i=1+o(1)$ and $v_1\le v_2$.
Put $q_z=b_z/(\lambda v_1)$ for $z\in T$ and $q=\sum_{z\in T}q_z$.
Send mass $q_z$ from tip 0 to each $z\in T$, leaving masses
$v_0-q,v_1,v_2$ on the tips. Write
$y$ for this nonnegative vector and
\[
       G=\tfrac14(\one^\tr y)^2-\tfrac12 y^\tr D y\ge0 .
\]
Then
\begin{equation}\label{eq:collapsedbound}
     C\le\tfrac{\lambda}{2}y^\tr D y
         =\tfrac{\lambda}{4}\Big(\sum v_i\Big)^2-\lambda G .
\end{equation}
Indeed the difference between the quadratic and collapsed
scores, divided by $\lambda$, is
\begin{equation}\label{eq:remainder}
 \sum_{z<r\in T} q_z q_r D_{zr}
  +\sum_{z\in T} q_z\big[
      (v_2-v_1)(D_{z0}+D_{z2}-D_{02})+
                         (v_0-q-v_2)D_{z0}\big]\ge0
\end{equation}
by the triangle inequality and
$v_0-q-v_2=(l_{01}-l_{12})/v_1\ge0$.

Let $A=\max_{r\in N} a_r$, taken as zero if $N$ is empty.
The first term on the right in \eqref{eq:collapsedbound} is a
candidate in the restricted maximum \eqref{eq:formula}. The
true score exceeds it by assumption. Moving $N$ changes the
original score by at most $2A\sum w_{ij}$ by triangles and
leaves the added weights untouched. Hence $A>0$ and
$G=O(A/\lambda)$. Pass to a subsequence fixing the permutation
of the tips and with all $a_r/A$ convergent for $r\in N$.

\subsubsection*{Two local comparisons}
For any vertex $z$ and tip $i$, write $x=D_{zi}$ and
$\delta_j(z)=D_{zj}-D_{ij}$ for the two other tips $j,k$,
using the same notation for $k$. Whenever $x$ is at least
a fixed positive multiple of $A$ we have
\begin{equation}\label{eq:transfer}
       x+\delta_j(z)+\delta_k(z)\le o(x).
\end{equation}
Indeed transfer mass $h=\lambda^{-1/2}$ in $y$ from $i$
to $z$. The nonnegative quadratic deficit after transfer is
$G-h((Dy)_z-(Dy)_i)+h^2x$. As $y$ differs in $\ell_1$ by
$o(1)$ from unit mass at each of the three tips,
the left side of \eqref{eq:transfer} is at most
$G/h+hx+o(x)=o(x)$ using the triangle inequality.

Take $r\in N$ of color $i$ with $a=a_r$ and $a/A$ tending
to a positive limit. Then for both other tips
\begin{equation}\label{eq:loss1}
                         \delta_j(r)\le-a/24+o(a).
\end{equation}
To see this take $M$ at distance $a$ from $i$ on side $ik$
of length $d$. By comparison and the triangle inequality,
\[
 D_{rM}^2\le(a/d)\big[(d+\delta_k(r))^2-(d-a)^2\big]
             \le2a(a+\delta_k(r)).
\]
Also $D_{Mj}\le D_{ij}-a/3$ for all sufficiently large
indices. Indeed the upper bound for $D_{Mj}^2$ is
$D_{ij}^2+a[(D_{kj}^2-D_{ij}^2)/d-d+a]$, with bracket tending
to $-L$. Thus by \eqref{eq:transfer},
\[
 \delta_j(r)\le-a/3+\sqrt{2a(a+\delta_k(r))}
        \le-a/6+3(a+\delta_k(r))\le-a/6-3\delta_j(r)+o(a).
\]

Next, for any $z$ with $x=D_{zi}\ge a$ we claim
\begin{equation}\label{eq:loss2}
                       D_{rz}-D_{iz}\le 3a/4+o(a).
\end{equation}
By \eqref{eq:transfer} at $r,z$, one of $j,k$, say $j$,
satisfies $-\delta_j(r)/a-\delta_j(z)/x\ge1-o(1)$.
Take a point $M$ on side $ij$ at distance $H=ax/(a+x)$
from $i$, possible since $H\le a$. As in
\eqref{eq:incident}, with $d=D_{ij}$,
\[
 D_{rM}^2\le a^2+2H\delta_j(r)+H^2+
                     (H/d)(\delta_j(r)^2-a^2)
              \le a^2+2H\delta_j(r)+H^2 .
\]
Use $2aD_{rM}\le a^2+D_{rM}^2$ and similarly at $z$.
Adding gives $D_{rz}\le a+x-H/2+o(H)$.
Since $a/2\le H\le a$, this gives \eqref{eq:loss2}.

\subsubsection*{Comparing the scores}
We bound the true score minus $C$ using the \emph{original}
anchored classes, including $J$. For $r\in N$ of color $i$
charge the following single-vertex contribution
\[
 E_r=I_r a_r+B_{rj}\delta_j(r)+B_{rk}\delta_k(r)
              +\sum_{z\in U} w_{rz}(D_{rz}-D_{iz}) .
\]
For same-color edges this uses the triangle bound, counting
$a_r$ for each endpoint in $N$. If $r$ is free and unselected,
use the selected neighbor $z\in J$ fixed above.
Subtract from $E_r$ the saving
$w_{rz}(a_r+D_{iz}-D_{rz})$. These edges are all different.

For edges between distinct anchored classes with at least
one endpoint in $N$ the linear bound needs at most $o(A)$ extra.
In fact for $r$ at $i$ and $z$ at $j$, Ptolemy gives
\[
 D_{rz}\le\frac{D_{rj}D_{zi}+a_ra_z}{D_{ij}}
   \le D_{ij}+\delta_j(r)+\delta_i(z)+2a_ra_z/D_{ij},
\]
where the deltas are relative to the respective colors.
This is also valid for a tip with zero displacement. If
$z\in J$ the term $\delta_i(z)$ is already included in $C$.
Since $a_z=o(1)$ at every anchored vertex, the last term
is $o(A)$ when $r\in N$. This accounts for all edges.

Contributions with $a_r=o(A)$ are negligible. For the others,
use \eqref{eq:transfer} on the two terms with common coefficient
$m_r$, \eqref{eq:loss1} on their excess coefficients, and
\eqref{eq:loss2} for every neighbor in $U$, whose distance
from $i$ stays positive. This gives
\[
 E_r\le
 -a_r\left[(m_r-I_r-u_r)+\frac{u_r}{4}
                          +\frac{|B_{rj}-B_{rk}|}{24}\right]+o(a_r).
\]
The bracket is nonnegative by \eqref{eq:localorder}. Its
limit vanishes only for a free vertex. In that case the subtracted
saving is at least $w_{rz}(a_r/4-o(a_r))$ by \eqref{eq:loss2},
with $w_{rz}\to w^0_{rz}>0$.
Thus every contribution of positive limiting relative displacement
has a strictly negative upper bound after division by $A$ and
taking the upper limit. At least one has relative displacement
one. There are finitely many terms, so the true score is eventually below
$C$, contradicting \eqref{eq:collapsedbound}. This proves
Theorem~\ref{thm:dominant}. \hfill$\square$

\subsection{Disjoint cliques}

For example take unit weights on a disjoint $K_n$ with
$n=3m+\epsilon\ge4$, $\epsilon\in\{-1,1\}$. For all sufficiently
large $\lambda$,
\[
 \Gamma_F(\lambda K_3\sqcup K_n)
   =\frac{9\lambda+n^2}{4}-\frac{\lambda}{4(\lambda+m^2)}.
\]
Indeed the optimal class sizes on $K_n$ are $m,m,m+\epsilon$.
Thus the crossing weights after adding the triangle are
$A,A+\epsilon m,A+\epsilon m$ with $A=\lambda+m^2$, giving the
formula by \eqref{eq:formula}. The first term is the sum of the
separate exponents \cite{Wang}. The loss tends to $1/4$. This
does not yield a threshold covering $\lambda=1$.

For $n\ge5$ the relaxation using only $\cat$ and $Z\le1$
attains that entire first term. Use the Euclidean product of
two stars of radii $3/8$ and $n/(4(n-1))$, with each set
of leaves over the center of the other star. Cross distances
are below $1/2$, and on each set uniform mass maximizes the
quadratic test with value one. Splitting any probability between
these sets therefore gives $Z\le1$. The separate uniform tests
give the matching upper bound. For $n=4$ use second radius
$33/100$ instead. The same argument gives $Z\le1$, and the
score $9\lambda/4+3.96$ still exceeds the graph exponent for
large $\lambda$. Compare the tree products of \cite[\S9.2]{Wang}
and \cite[Theorem~8.15]{Tomar}, and Jiang's strict gap for a
weighted triangle and tetrahedron sharing a vertex \cite{Jiang}.

\subsection{Uniformity over graph sizes}

\begin{corollary}\label{cor:gap}
Fix $\gamma>0$. The constants in Theorem~\ref{thm:dominant}
can be chosen depending only on $\gamma$ if $\sum w_{rl}\le1$
and each coloring fixing the tips either attains $C_S$ or
loses at least $\gamma$. This holds for all finite vertex sets.
\end{corollary}

\begin{proof}
For bounded order there are only finitely many possible sets
of maximizing colorings. Within each choice the conditions
are closed, so the compact version just proved applies.

We give a reduction to bounded order. Keep the tips and each
other vertex of weighted degree at least $\gamma$. Write $H$ for
this set, of size at most $3+2/\gamma$, and call the remaining
vertices light. Recoloring any one light vertex of an optimal
coloring preserves optimality, so arbitrary successive changes
are possible. Hence light vertices form an independent set by
mixed differences, and have equal total weights to all three
classes of $H$ in every optimal coloring.

Fix a maximizing spectral table $D$ for $w+\Lambda$. For each
nonisolated light vertex $r$, form a vector with coordinates
\[
       d_r=\sum_{i\in H}w_{ri},\qquad
       \sum_{i\in H}w_{ri}D_{ri},\qquad
       \left(\max_{j\in S}\sum_{i\in H:\,c(i)\ne j}w_{ri}\right)_c ,
\]
where $c$ ranges over colorings of $H$ fixing the tips. Preserve
the sum of these vectors by multiplying at most $2+3^{|H|-3}$
of them by nonnegative coefficients and deleting all others.
Indeed a linear dependence among the remaining vectors permits
a change of coefficients until one reaches zero. Apply these
multipliers to the corresponding incident weights, retaining
all weights within $H$.

This preserves total weight, spectral score at $D$ and the
best extension value of every $c$. Consequently the optimal
restrictions to $H$ are unchanged. For each such restriction all
remaining light vertices are still balanced and independent,
so every extension is optimal. All other restrictions lose at
least $\gamma$. Thus the reduced problem has the same gap
condition. Its graph exponent is at least the original score,
since restricting to the retained sites and normalizing can only
increase the distances. The rate is positive since the retained
edges have positive total score.

For a fixed optimal $c$, the three crossing totals contributed by
light vertices range in the convex hull of the three outcomes
obtained by coloring all of them alike. Indeed their contributions
are multiples of the same three vectors, with multipliers
$d_r/3$. The three extreme outcomes therefore agree before and
after reduction. The tripod objective optimized over tripods is
convex in these totals, as a supremum of linear functions.
It follows that every candidate from an optimal coloring of
the reduced graph is bounded by the best such value on the
original graph. Applying the bounded-order result now gives
the desired upper bound. The lower bound and the formula for
each coloring hold as before, uniformly since all $b_{ij}\le1$.
\end{proof}

\subsection{Maximizing spectral tables}

\begin{corollary}\label{cor:large}
For fixed $w$ in Theorem~\ref{thm:dominant}, possibly decreasing
$\eta$ and increasing $\lambda_0$, the following holds for every
maximizing spectral table. Discard isolated vertices of $w+\Lambda$
and identify sites at distance zero. There are at most four sites.
The entire remaining table is a convex combination of at most
three optimal merge tables. Outside a finite union of lines in the
space of the three increments there are just three sites, the tips.
\end{corollary}

\begin{proof}
It suffices again to work along a putative sequence of exceptions.
Use the proof of Theorem~\ref{thm:dominant} with the true score
now equal to the restricted maximum. The limiting argument only
needs a weak lower bound, so the selection and collapse still
apply. If $A>0$ along a subsequence, $G=O(A/\lambda)$ as before,
and the same estimates give a strict loss compared with $C$,
a contradiction. Hence eventually $A=0$, $G=0$, and all the
bounds on the collapsed score are equalities.

Only the vertices of $T$ could give further sites. Ignore those
with $b_z=0$, which are isolated. If none remain we have an
optimal merge on the tips. Otherwise the first sum of
\eqref{eq:remainder} vanishes, so all the remaining vertices
of $T$ coincide at a single site $X$. By first variation
$(Dy)_i=\one^\tr y/2$ at all tips and at $X$.

If $X$ coincides with a tip the table is itself an optimal merge.
Otherwise equality in the split comparison forces
$l_{01}=l_{12}$. If $l_{02}>l_{01}$ it further forces
$D_{X0}+D_{X2}=D_{02}$. At fraction $u=D_{X0}/D_{02}\in(0,1)$
along side $02$, squared comparison bounds the squared distance
to $X$ by
$(1-u)D_{X0}^2+uD_{X2}^2-u(1-u)D_{02}^2=0$.
At this point the distance to tip 1 is strictly below linear
interpolation by the same comparison, since
$|D_{01}-D_{12}|<D_{02}$ eventually as all three sides tend
to $L$. All other
distances to the support of $y$ are convex along this side,
so the potential at $X$ would be strictly below the common
endpoint value. Thus $\Lambda_{ij}+c_{ij}$ must be the same
on all three edges. There are finitely many choices for $T$
and for the coloring of its complement, giving the stated lines.

In the remaining case the split masses after rescaling are
$(1,1,1,t)$ with $t=B/(\Lambda_{12}+c_{12})\in(0,1)$.
Let $P=(3+t)/2$ and $z_i=D_{Xi}$. The potential equations give
\[
        \sum_i z_i=P,\qquad D_{jk}=(1-t)P/2+t z_i ,
                    \qquad\{i,j,k\}=S .
\]
Since $D_{jk}\le P-z_i$, we have $z_i\le P/2$.
Merge $X$ into $i$ with probability $1-2z_i/P$.
These probabilities sum to one. In outcome $i$ use sides
$P/2$ at $i$ and $(1-t)P/2$ opposite $i$. These are the optimal
tripod distances for the coloring placing all of $T$ at $i$,
by the formula for $R$ in the proof of Theorem~\ref{thm:dominant}.
Each choice has the same optimal score by symmetry of the
three coefficients before placing $T$. The displayed equations
show that the average recovers every entry of the table.
\end{proof}

The four-site alternative is a necessary form, without any claim
that a spectral point with four distinct sites of this form exists.

\subsection{Sharp penalties for displacement}

For any weighting $u\ge0$ let $b^u(c)$ be its three crossing
totals for a coloring $c$ fixing the tips. Write $C(c;u)$ for
their sum, $C_S(u)$ for the maximum of these sums, and
$\mathcal B(u)$ for the convex hull of the vectors $b^u(c)$
of maximizing colorings. These data involve just three-cuts.

\begin{corollary}\label{cor:penalty}
Fix $w,h\ge0$ on the pairs of a fixed vertex set, $h\ne0$. Then
\[
 \lim_{\lambda\to\infty,\ \Lambda_{ij}/\lambda\to1}
   \inf_{\varphi:\, h\cdot D^\varphi>0}
       \frac{\Gamma_F(w+\Lambda)-(w+\Lambda)\cdot D^\varphi}
            {h\cdot D^\varphi}
    = \min_{c:\, C(c;h)>0}\frac{C_S(w)-C(c;w)}{C(c;h)} .
\]
The limit is uniform in the field. More precisely, for fixed
$s\ge0$ the inequality
\begin{equation}\label{eq:large-penalty}
      (w+\Lambda)\cdot D^\varphi+s\, h\cdot D^\varphi
                                    \le\Gamma_F(w+\Lambda)
\end{equation}
holds at every spectral point for all sufficiently large, nearly
equal increments as in Theorem~\ref{thm:dominant} if and only if
$\mathcal B(w+sh)=\mathcal B(w)$.
\end{corollary}

\begin{proof}
By spectral representation \eqref{eq:large-penalty} for all points
is equivalent to equality of the graph exponents for $w$ and
$w+sh$ with the same increments. Theorem~\ref{thm:dominant}
applies separately to these two fixed weightings. The optimized
tripod score is convex in the three coefficients. Hence equal
hulls suffice.

For necessity, for three positive arguments near equal ratios
the tripod score is
\[
 \Phi(a,b,c)=\frac{(ab+bc+ca)^2}{4abc}
 =L(a+b+c)+
      \frac{(ab-ac)^2+(ab-bc)^2+(ac-bc)^2}{8abc}.
\]
Thus for a fixed three-vector $x$, writing $x^\circ$ for $x$
minus its coordinate mean,
\[
 \Phi(\lambda\one+x)=9\lambda/4+L\sum_i x_i
                    +\frac{3}{8\lambda}\|x^\circ\|_2^2+O_x(\lambda^{-2}).
\]
Equal increments first force $C_S(w+sh)=C_S(w)$. Then the
old maximizing vectors still occur because the added crossing
weights are nonnegative and their sum there must vanish.
If a new maximizing vector $b$ lies outside the old hull, choose
a vector $d$ of sum zero with $d^\tr b>d^\tr a$ for every old
maximizing vector $a$. This is possible by strict separation
and the common coordinate sum. For sufficiently large fixed $k$,
$\|(kd+b)^\circ\|_2^2>\|(kd+a)^\circ\|_2^2$ for all those
finitely many $a$. Take $\Lambda=\lambda\one+k(d-(\min_i d_i)\one)$.
The expansion gives strict inequality of the two exponents for
all sufficiently large $\lambda$, proving necessity.

There is a coloring with $C(c;h)>0$ since $h$ has a positive
edge. The spectral representation and the equilateral tripod
therefore also give points with $h\cdot D^\varphi>0$.
Below the displayed minimum no new maximizer can arise and the
hulls agree. Above it the maximum cut weight strictly increases.
In that case even along an arbitrary sequence of the indicated
increments, a coloring with that increased weight improves the
score for large $\lambda$. Indeed use the tripod optimizing
$\Lambda$ alone on that coloring. It tends to the equilateral
tripod, and the old score is at most the optimum for $\Lambda$
alone plus $L C_S(w)+o(1)$ by Theorem~\ref{thm:dominant}.
This proves the limit, including when it is zero.
\end{proof}

Suppose, for example, that the original maximizing coloring $c$
is unique and there is a vertex outside $S$. In the limit formula
one can replace the denominator and its positivity condition by
$\max_{r\notin S}D^\varphi_{r,c(r)}$ and its positivity. The limit
then equals the gap to the second-best coloring fixing the tips.
Indeed take the minimum of the formulas for $h$ a single unit
weight from $r$ to its prescribed tip. Each other coloring changes
at least one such vertex. This gives a sharp limiting coefficient
in a distance estimate of the kind considered in \cite[\S7.2]{Wang}.
\section*{Research process}
AI agents developed the arguments, searched the literature,
implemented and ran the computations, and drafted and revised
this text. Additional AI agents reviewed earlier drafts and the
integer checker. The argument uses an earlier private analysis of
polynomial multiplication at contact. The sign estimate adapts
the four-point calculation in the separate private manuscript
\emph{Sharp cut bounds for Ptolemy--Zhou metrics}. Both arguments
are included here. The integer verification is part of the proof.
A Lean companion checks the construction from first-order
price and set comparisons to the joint assignment under the
stated pair inequalities. This includes Lemma~\ref{lem:sign},
the specific schedule and its rounded lines, and the analytic
case of two range-zero sites. Separate Lean proofs check the passage
to first-order limits for an entering input, the tangents and
logarithm remainder, the geometric and sign bounds, the near-tip
rescaling, the general integer certificate rules, the partition
into 49 cases and parts of the rigidity proof. The quantitative
converse through the assignment bound is also formalized. The
tensor and continuum inputs, the actual proof trees, the full
rigidity argument and the full application to large triangle
weights remain outside that formalization. Separate Lean lemmas
check the split comparison and finite versions of the local
estimates in that application. No independent human review is claimed.


\begin{thebibliography}{10}
\bibitem{MM} OpenAI,
\href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/The-matrix-multiplication-exponent-is-nine-fourths-November-24-2026/build}{\emph{The matrix multiplication exponent is nine fourths}},
preprint, 24 November 2026, revision \texttt{3344da5}.

\bibitem{Geometry} OpenAI,
\href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/build}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}},
preprint, 24 November 2026, revision \texttt{3344da5}.

\bibitem{Source} OpenAI,
\href{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/lean/OAI/LinearAlgebra/SpectralBooks/IntersectingSubmodularity.lean\#L28-L44}{\texttt{IntersectingSubmodularity.lean}},
Lean source in \texttt{openai/math}, revision \texttt{3344da5} (2026).

\bibitem{Strassen} V.~Strassen,
\href{https://doi.org/10.1515/crll.1988.384.102}{\emph{The asymptotic spectrum of tensors}},
J.~Reine Angew.~Math. \textbf{384} (1988), 102--152.

\bibitem{Tomar} T.~S.~Tomar,
\emph{Euclidean prices for tensors and graphs},
\href{https://hexagonmath.org/pdf/2612.00226v5}{hexagon:2612.00226v5} (2026).

\bibitem{Wang} Z.~Wang, Y.~Cao, H.~Li and X.-S.~Gao,
\emph{Three-block bounds for the asymptotic rank of weighted graph tensors},
\href{https://arxiv.org/abs/2611.37796v1}{arXiv:2611.37796v1} (2026).

\bibitem{Zhou} H.~Zhou,
\emph{Asymptotic rank of weighted graph tensors via completely positive bounds},
\href{https://arxiv.org/abs/2610.34273v3}{arXiv:2610.34273v3} (2026).

\bibitem{Spectral} H.~Zhou,
\emph{Asymptotic spectral geometry and the complexity of tensors},
\href{https://arxiv.org/abs/2611.38525v3}{arXiv:2611.38525v3} (2026).

\bibitem{Jiang} W.~Jiang,
\href{https://github.com/WenJ234/graph-tensor-asymptotic-rank/blob/4724f24fae7126478d08c52f2b43ed6bec54cfce/nine-edge/strict-pz-gap-Wen-Jiang.pdf}{\emph{A strict Ptolemy--Zhou relaxation gap for a fixed
six-vertex graph tensor}}, preprint, 1 December 2026.
\end{thebibliography}
\end{document}